%% file: main.tex
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{mathpazo}
\usepackage{amsmath,amsthm,amssymb}
\usepackage{graphicx,booktabs,array,longtable}
\usepackage{tikz}\usetikzlibrary{arrows.meta}
\usepackage{tocloft}
\usepackage{xcolor}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{hyperref}
\definecolor{linkblue}{RGB}{22,76,128}
\hypersetup{colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue,
 pdftitle={McKean's entropy conjecture fails at every order beyond the second. The derivatives of entropy alternate in sign for every two atoms and for no three atoms on a line},
 pdfauthor={Eren Ercan}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\renewcommand{\Pr}{\mathbb P}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\sech}{sech}
\DeclareMathOperator{\erf}{erf}
\DeclareMathOperator{\erfc}{erfc}
\DeclareMathOperator{\He}{He}
\DeclareMathOperator{\Real}{Re}
\DeclareMathOperator{\Imag}{Im}
\title{\vspace{-2.7em}McKean's entropy conjecture fails\\ at every order beyond the second\\[3pt]
\large The derivatives of entropy alternate in sign for every two atoms\\
and for no three atoms on a line}
\author{Eren Ercan\\\small\href{mailto:eren321@gmail.com}{eren321@gmail.com}}
\date{\small 23 December 2026\vspace{-1.25em}}
\begin{document}
\maketitle
\begin{abstract}
Let $h(t)$ be the entropy of $X+\sqrt t\,Z$, where $Z$ is an independent standard Gaussian. McKean conjectured in 1966 that among laws of given variance the Gaussian minimises $(-1)^{n-1}h^{(n)}(t)$ for every $n$, and proved this for $n=1,2$. We show that the inequality is false for every $n\ge3$, already when $X$ takes two values and one of them is rare enough.

For every law with two atoms, the signs of $h',h'',h''',\dots$ alternate at all times. This holds in every dimension and after any additional Gaussian noise. On the line, with weights $p$ and $q$,
\[
 (\sqrt p-\sqrt q)^2<\frac{2\,t^n}{(n-1)!}\,(-1)^{n-1}h^{(n)}(t)<(\sqrt p+\sqrt q)^2\qquad(n\ge1,\ t>0),
\]
and both constants are best possible. McKean's inequality holds for two atoms at every order and every time exactly when the smaller weight is at least $p_*=1/14877.85\ldots$

For every law with three atoms on a line, whatever the positions and the weights, some derivative of $h$ has the wrong sign. The same is true after Gaussian smoothing, which gives log-concave examples. At the vertices of an equilateral triangle both behaviours occur. Toscani's entropy power conjecture fails at order three for every nondegenerate finitely supported law.

For every law on the line $|h^{(n)}(t)|\le C^n(n!)^2t^{-n}$. Three atoms attain this growth, while two atoms stay below $(n-1)!\,t^{-n}$.
\end{abstract}

{\small\setlength{\parskip}{0pt}\renewcommand{\cftsecfont}{\normalfont\small}\renewcommand{\cftsecpagefont}{\normalfont\small}\tableofcontents}
\clearpage

\section*{Table of results}
\addcontentsline{toc}{section}{Table of results}
\renewcommand{\arraystretch}{1.15}
{\small
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.27\textwidth}>{\raggedright\arraybackslash}p{0.49\textwidth}>{\raggedright\arraybackslash}p{0.18\textwidth}@{}}
\toprule
Law of $X$ & Conclusion & Statement and proof\\
\midrule
\endfirsthead
\toprule
Law of $X$ & Conclusion & Statement and proof\\
\midrule
\endhead
Two atoms in $\R^d$, plus $N(0,\Sigma)$ with any $\Sigma\succeq0$ & All derivatives of the entropy alternate in sign. On the line the normalised derivatives lie between $(\sqrt p-\sqrt q)^2$ and $(\sqrt p+\sqrt q)^2$, both best possible & \hyperref[thm:two]{Theorem \ref*{thm:two}}; \hyperref[sec:two]{proof}\\
Two atoms, one of them rare & McKean's inequality fails at every order $n\ge3$. At order three it fails for weights $10^{-50}$ and $1-10^{-50}$ at $t=3/200$ & \hyperref[thm:orders]{Theorem \ref*{thm:orders}}; \hyperref[sec:orders]{proof}\\
Two atoms, weights $p\le q$ & McKean's inequality holds at every order and time if and only if $p\ge p_*=6.7214000679\ldots\cdot10^{-5}$ & \hyperref[thm:mckean]{Theorem \ref*{thm:mckean}}; \hyperref[sec:mckean]{proof}\\
Three atoms on a line, any positions, any weights & Some derivative of the entropy has the wrong sign. The same holds for every law on $m\ge3$ consecutive terms of an arithmetic progression & \hyperref[thm:three]{Theorem \ref*{thm:three}}; \hyperref[sec:three]{proof}\\
Equal mixture of $N(-1,1)$, $N(0,1)$, $N(1,1)$ & Strictly log-concave density, and some derivative of the entropy has the wrong sign & \hyperref[cor:logconcave]{Corollary \ref*{cor:logconcave}}\\
Atoms $-1,0,1$ with weights $\frac{399}{800},\frac1{400},\frac{399}{800}$ & The tenth derivative of the entropy is positive at $t=3/32$ & \hyperref[thm:ten]{Theorem \ref*{thm:ten}}; \hyperref[sec:explicit]{proof}\\
Vertices of a regular simplex in $\R^d$, $d\ge2$ & The derivatives alternate when one weight is close to $1$. For equal weights some derivative has the wrong sign & \hyperref[thm:simplex]{Theorem \ref*{thm:simplex}}; \hyperref[sec:simplex]{proof}\\
Any nondegenerate finitely supported law in $\R^d$ & The third derivative of the entropy power is negative at some time & \hyperref[thm:power]{Theorem \ref*{thm:power}}; \hyperref[sec:power]{proof}\\
Any law on the line & $|h^{(n)}(t)|\le4(n-1)!\,(2n)^n\,t^{-n}$. Three atoms with a rare middle one attain the growth $(n!)^2$ & \hyperref[thm:size]{Theorem \ref*{thm:size}}; \hyperref[sec:size]{proof}\\
Binary input in Gaussian noise & Single integrals for the minimum mean-square error, the mutual information and the capacity. The error is completely monotone in the signal-to-noise ratio if and only if the input is fair & \hyperref[thm:channel]{Theorem \ref*{thm:channel}}; \hyperref[sec:channel]{proof}\\
\bottomrule
\end{longtable}}

\section{Introduction}\label{sec:intro}

Let $X$ be a random vector in $\R^d$, let $Z\sim N(0,I_d)$ be independent of $X$, and let $p_t$ be the density of $X_t=X+\sqrt t\,Z$ for $t>0$. Put
\[
 h(t)=-\int p_t\log p_t,\qquad J(t)=\int\frac{|\nabla p_t|^2}{p_t},\qquad h'(t)=\tfrac12J(t),\qquad N(t)=\frac{\ee^{2h(t)/d}}{2\pi\ee}.
\]
Three conjectures concern the higher derivatives of $h$. For all $n\ge1$ and $t>0$ they read
\begin{align}
 &(-1)^{n-1}h^{(n)}(t)\ge0, \label{GCM}\tag{CM}\\
 &(-1)^{n-1}h^{(n)}(t)\ge(-1)^{n-1}h_G^{(n)}(t),\qquad G\ \text{Gaussian with }\Cov G=\Cov X, \label{McK}\tag{McK}\\
 &(-1)^{n-1}N^{(n)}(t)\ge0. \label{EP}\tag{EP}
\end{align}
McKean \cite{McKean} stated \eqref{McK} on the line and proved it for $n=1,2$. Cheng and Geng \cite{CG} proved \eqref{GCM} on the line for $n\le4$ and conjectured it for all $n$. For all $n$ together it says that $J$ is \emph{completely monotone}: $(-1)^kJ^{(k)}\ge0$ on $(0,\infty)$ for every $k\ge0$. Toscani \cite{Toscani} stated \eqref{EP}, whose case $n=2$ is Costa's theorem \cite{Costa,Villani}. At every order \eqref{EP} implies \eqref{McK} \cite{Wang}, and \eqref{McK} implies \eqref{GCM}. For log-concave laws on the line \eqref{McK} holds for $n\le5$ \cite{ZAG}.

\begin{figure}[t]
\centering
\input{fig_maps.tex}
\caption{Two atoms against three. Top: the normalised derivatives $a_k(t)=\frac{t^{k+1}}{k!}(-1)^kJ^{(k)}(t)$ for equal weights and unit spacing, as functions of the order $k$ and the time $t$. Complete monotonicity means that no red appears. For two atoms $0<a_k(t)<2$ by \eqref{two-line}. For three atoms the oscillation grows, and its negative parts are red. Bottom: the same quantities at $t=\frac12$. For a single atom $a_k(t)=1$.}
\label{fig:maps}
\end{figure}

Gu and Sellke \cite{GS} found a law with $17$ atoms for which \eqref{GCM} fails at $n=5$. Log-concave and planar counterexamples followed \cite{ZFGWlog,ZFGWhex}. We determine what happens for two atoms and for three atoms on a line. For a matrix $A$ we write $A+t$ for $A+tI$.

\begin{theorem}[Two atoms]\label{thm:two}
Let $X=x_1$ with probability $p$ and $X=x_2$ with probability $q=1-p$, where $x_1\ne x_2$ in $\R^d$ and $0<p<1$. Let $\Sigma\succeq0$ and let $J$ be the Fisher information of $X+N(0,\Sigma)+\sqrt t\,Z$. Then $J$ is completely monotone. More precisely, let $\Sigma_\perp$ be the compression of\/ $\Sigma$ to $(x_1-x_2)^\perp$. For every $k\ge0$ and $t>0$,
\begin{equation}\label{two-band}
 \Bigl|\frac{(-1)^k}{k!}J^{(k)}(t)-\tr(\Sigma+t)^{-k-1}\Bigr|<2\sqrt{pq}\,\bigl[\tr(\Sigma+t)^{-k-1}-\tr(\Sigma_\perp+t)^{-k-1}\bigr].
\end{equation}
On the line with $\Sigma=0$ this is
\begin{equation}\label{two-line}
 (\sqrt p-\sqrt q)^2<\frac{t^{k+1}}{k!}(-1)^kJ^{(k)}(t)<(\sqrt p+\sqrt q)^2 ,
\end{equation}
and both constants are best possible for every $p$.
\end{theorem}

Equation \eqref{two-band} gives complete monotonicity because $2\sqrt{pq}\le1$ and $\tr(\Sigma_\perp+t)^{-k-1}\ge0$. Cheng \cite{Cheng} used mixtures of two Gaussians with equal variances as a test for \eqref{GCM}. By Theorem~\ref{thm:two} this test never detects a failure.

\begin{theorem}[McKean's inequality fails from order three]\label{thm:orders}
For every $n\ge3$ there is $\varepsilon_n>0$ such that the inequality \eqref{McK} of order $n$ fails at some time for every law with two atoms on the line whose smaller weight is below $\varepsilon_n$. For example, let $\Pr(X=1)=p$ and $\Pr(X=-1)=1-p$, and put $\sigma^2=\Var X$. Then
\begin{align*}
 p&=10^{-50},\ t=\tfrac3{200}: & J''(t)-\frac{2}{(t+\sigma^2)^3}&=-2.03442959\ldots\cdot10^{-43}, &&(n=3)\\
 p&=10^{-20},\ t=\tfrac1{25}: & -J'''(t)-\frac{6}{(t+\sigma^2)^4}&=-1.73973186\ldots\cdot10^{-13}, &&(n=4)\\
 p&=10^{-13},\ t=\tfrac1{15}: & J^{(4)}(t)-\frac{24}{(t+\sigma^2)^5}&=-2.57851436\ldots\cdot10^{-5}. &&(n=5)
\end{align*}
\end{theorem}

At orders three and four the sign statement \eqref{GCM} is a theorem \cite{CG}, so there the failure concerns Gaussian optimality alone. The weight at which the inequality breaks grows quickly with the order. Numerically it is $2.7\cdot10^{-46}$ at order three, $7.0\cdot10^{-13}$ at order five and $3.0\cdot10^{-7}$ at order ten (Table~\ref{tab:pn}).

\begin{theorem}[McKean's inequality for two atoms]\label{thm:mckean}
Let $X$ have two atoms on the line with weights $p\le q$, and let $\sigma^2\ge0$. The inequality \eqref{McK} holds for $X+N(0,\sigma^2)$ at every order $n\ge1$ and every $t>0$ if and only if $p\ge p_*$, where
\[
 p_*=6.7214000679592134\ldots\cdot10^{-5}=\frac1{14877.8526778517\ldots}.
\]
If $p\ge p_*$, then in every dimension and for every $\Sigma\succeq0$ the Fisher information of Theorem~\ref{thm:two} satisfies
\[
 (-1)^kJ^{(k)}(t)\ge k!\,\tr(C+t)^{-k-1}\qquad(k\ge0,\ t>0),\qquad C=\Cov X+\Sigma .
\]
\end{theorem}

\begin{theorem}[Three atoms]\label{thm:three}
Let $X$ have exactly three atoms and let them lie on a line in $\R^d$. For all positions and all positive weights, and for $X+N(0,\sigma^2I)$ with any $\sigma^2\ge0$, there are $k$ and $t$ with $(-1)^kJ^{(k)}(t)<0$. The same holds
\begin{enumerate}[label=(\alph*),nosep]
\item for every law supported on $m\ge3$ consecutive terms of an arithmetic progression on a line, with any positive weights;
\item for every set of at least three points on a line, for all weights outside a proper algebraic subset of the simplex of weights.
\end{enumerate}
\end{theorem}

\begin{corollary}\label{cor:logconcave}
Let $X$ have exactly three atoms in $[-1,1]$. Then $X+N(0,1)$ has a strictly log-concave density, and some derivative of its entropy along the heat flow has the wrong sign.
\end{corollary}

An arbitrarily small third atom therefore destroys complete monotonicity. In the plane this can be avoided.

\begin{theorem}[Regular simplices]\label{thm:simplex}
Let $d\ge2$ and let $X$ be supported on the $d+1$ vertices of a regular simplex in $\R^d$.
\begin{enumerate}[label=(\alph*),nosep]
\item There is $\varepsilon_d>0$ such that $J$ is completely monotone whenever the largest weight exceeds $1-\varepsilon_d$.
\item If all weights are equal, then $(-1)^kJ^{(k)}(t)<0$ for some $k$ and $t$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Entropy power]\label{thm:power}
Let $X$ have finite support in $\R^d$ and at least two atoms. Then $N'''(t)<0$ for some $t>0$. For $X+N(0,\sigma^2I)$ with any $\sigma^2\ge0$ the inequality \eqref{EP} fails at some order and time.
\end{theorem}

The three conjectures thus separate on laws with two atoms: \eqref{GCM} always holds, \eqref{McK} holds exactly for $p\ge p_*$, and \eqref{EP} never holds.

\begin{theorem}[Size of the derivatives]\label{thm:size}
For every law of $X$ on the line,
\begin{equation}\label{size}
 |h^{(n)}(t)|\le4\,(n-1)!\,(2n)^n\,t^{-n}\qquad(n\ge1,\ t>0).
\end{equation}
Let $\Pr(X=0)=\frac1{1+\ee^k}$ and $\Pr(X=1)=\Pr(X=-1)$. Then, as $k\to\infty$,
\begin{equation}\label{size-three}
 \frac{t^{k+1}}{k!}(-1)^kJ^{(k)}(t)\Big|_{t=\frac1{2k}}=\frac{2\sqrt{2\pi}}k\Bigl(\frac k{\pi\ee}\Bigr)^k\Bigl[\cos\Bigl(\frac{k\pi}2-\frac\pi4\Bigr)+O\Bigl(\frac1k\Bigr)\Bigr].
\end{equation}
\end{theorem}

So $(n!)^2$ is the largest possible growth, up to a factor $C^n$. The derivatives in \eqref{size-three} are of this size with both signs. For two atoms \eqref{two-line} gives $|h^{(n)}(t)|<(n-1)!\,t^{-n}$.

\subsection*{Why two and three differ}
For two atoms at $\pm1$ there is a bounded function $g$ with
\[
 J(t)=\int_0^\infty\ee^{-ts}(1-g(s))\dd s,\qquad g(s)=\frac{2\sqrt{pq}}{\pi}\int_{-R}^{R}\frac{\sin\sqrt{R^2-u^2}}{\cosh(u+\lambda)}\dd u,\quad R=\sqrt{2s},\ \lambda=\tfrac12\log\tfrac qp .
\]
Since $\int\sech=\pi$, we have $|g|<2\sqrt{pq}\le1$, and $J$ is the Laplace transform of a positive function. McKean's inequality becomes the comparison $1-g(s)\ge\ee^{-4pqs}$.

For three atoms the behaviour of $J$ at complex times decides. Let $t=1/w$ with $\Real w=c$ fixed and $\Imag w\to\infty$. The zeros of the density $p_t$ come close to the real axis and separate it into cells, one for each atom. In each cell the density is governed by one atom, and an expansion in powers of the others produces terms $\ee^{-Vw/2}$ that do not decay. An atom contributes such terms only if it has a neighbour on each side. A Laplace transform of a positive measure cannot contain them, because its mean against $\ee^{\ii a\Imag w}$ vanishes for every $a>0$.

\section{Fisher information and complete monotonicity}\label{sec:prelim}

\subsection*{Posterior covariance}
Write $\varphi_t(y)=(2\pi t)^{-d/2}\ee^{-|y|^2/2t}$, so that $p_t(y)=\E\varphi_t(y-X)$. Differentiation gives
\begin{equation}\label{tweedie}
 \nabla\log p_t(y)=\frac{\E[X\mid X_t=y]-y}{t},\qquad \nabla^2\log p_t(y)=-\frac It+\frac{\Cov(X\mid X_t=y)}{t^2}.
\end{equation}
Since $J(t)=-\E\,\Delta\log p_t(X_t)$,
\begin{equation}\label{JM}
 J(t)=\frac dt-\frac{M(t)}{t^2},\qquad M(t)=\E\tr\Cov(X\mid X_t).
\end{equation}
If $X$ has atoms $x_j$ with weights $p_j$, then
\begin{equation}\label{Mfinite}
 M(t)=\int_{\R^d}\frac{\sum_{i<j}p_ip_j|x_i-x_j|^2\varphi_t(y-x_i)\varphi_t(y-x_j)}{\sum_jp_j\varphi_t(y-x_j)}\dd y .
\end{equation}
For finite support $J$ is real analytic on $(0,\infty)$. We use the normalised derivatives
\begin{equation}\label{ak}
 a_k(t)=\frac{t^{k+1}}{k!}(-1)^kJ^{(k)}(t)=\frac{2t^{k+1}}{k!}(-1)^kh^{(k+1)}(t),
\end{equation}
which equal $d$ for a single atom.

\subsection*{Two facts on Laplace transforms}
By Bernstein's theorem a function $F$ on $(0,\infty)$ is completely monotone if and only if $F(t)=\int_{[0,\infty)}\ee^{-ts}\mu(\!\dd s)$ for a positive measure $\mu$, which is then unique \cite[Ch.~IV]{Widder}. In particular, if $F(t)=\int_0^\infty\ee^{-ts}f(s)\dd s$ with $f$ continuous and of at most polynomial growth, then $F$ is completely monotone if and only if $f\ge0$.

\begin{lemma}\label{lem:continue}
Let $F$ be real analytic on $(0,\infty)$ and completely monotone on $(t_0,\infty)$ for some $t_0>0$. Then $F$ is completely monotone on $(0,\infty)$.
\end{lemma}
\begin{proof}
Let $F(t)=\int\ee^{-ts}\mu(\!\dd s)$ for $t>t_0$ and let $t_1$ be the abscissa of convergence of this integral. For a positive measure $t_1$ is a singular point of the analytic function that the integral defines \cite[Thm.~II.5b]{Widder}. This function agrees with $F$ on $(t_1,\infty)$, and $F$ is analytic at every positive point. Hence $t_1\le0$.
\end{proof}

The Fisher information of $X+N(0,\sigma^2I)$ along the heat flow is $J(\sigma^2+t)$. By Lemma~\ref{lem:continue} it is completely monotone if and only if $J$ is. The same holds for $J(t)-\tr(\Cov X+t)^{-1}$ and for $N'$, which are also real analytic on $(0,\infty)$. So additional noise $N(0,\sigma^2I)$ may be dropped in the proofs of Theorems~\ref{thm:mckean}, \ref{thm:three} and~\ref{thm:power}.

\section{Two atoms}\label{sec:two}

Let $B=1$ with probability $p$ and $B=-1$ with probability $q=1-p$, and put
\begin{equation}\label{Plam}
 P=4pq=\Var B,\qquad \lambda=\tfrac12\log\tfrac qp,\qquad \sqrt P=2\sqrt{pq}=\sech\lambda .
\end{equation}
Let $V(\gamma)=\E\Var(B\mid\sqrt\gamma B+Z)$ for $\gamma>0$, with $Z\sim N(0,1)$.

\begin{lemma}\label{lem:V}
$\displaystyle V(\gamma)=\sqrt P\,\frac{\ee^{-\gamma/2}}{\sqrt{2\pi\gamma}}\int_{-\infty}^\infty\ee^{-u^2/2\gamma}\sech(u+\lambda)\dd u .$
\end{lemma}
\begin{proof}
With $\varphi=\varphi_1$, the density of $\sqrt\gamma B+Z$ at $y$ is $\varphi(y)\ee^{-\gamma/2}(p\ee^{\sqrt\gamma y}+q\ee^{-\sqrt\gamma y})$, and $\Var(B\mid y)=4pq(p\ee^{\sqrt\gamma y}+q\ee^{-\sqrt\gamma y})^{-2}$. Since $p\ee^u+q\ee^{-u}=\sqrt P\cosh(u-\lambda)$, the substitution $u=-\sqrt\gamma y$ gives the claim.
\end{proof}

\begin{proposition}[Spectral density]\label{prop:g}
For $s\ge0$ put $R=\sqrt{2s}$ and
\begin{equation}\label{g}
 g(s)=\frac{\sqrt P}{\pi}\int_{-R}^{R}\sin\sqrt{R^2-u^2}\;\sech(u+\lambda)\dd u .
\end{equation}
Then $|g(s)|<\sqrt P$ for all $s$, $g(s)=\sqrt P\sin R+o(1)$ as $s\to\infty$, and
\begin{equation}\label{Q}
 \tau^{-2}V(1/\tau)=\int_0^\infty\ee^{-\tau s}g(s)\dd s\qquad(\tau>0).
\end{equation}
\end{proposition}
\begin{proof}
The bound follows from $\int\sech=\pi$ and $|\sin|\le1$. For fixed $u$ we have $\sqrt{R^2-u^2}-R\to0$, and dominated convergence gives the limit. For \eqref{Q} we use
\begin{equation}\label{sinL}
 \int_0^\infty\ee^{-\tau s}\sin\sqrt{2s}\,\dd s=\sqrt{\tfrac\pi2}\;\tau^{-3/2}\ee^{-1/2\tau}.
\end{equation}
By Lemma~\ref{lem:V} and \eqref{sinL},
\begin{align*}
 \tau^{-2}V(1/\tau)&=\frac{\sqrt P}{\sqrt{2\pi}}\,\tau^{-3/2}\ee^{-1/2\tau}\int_{-\infty}^\infty\ee^{-\tau u^2/2}\sech(u+\lambda)\dd u\\
 &=\frac{\sqrt P}{\pi}\int_{-\infty}^\infty\sech(u+\lambda)\int_0^\infty\ee^{-\tau(s'+u^2/2)}\sin\sqrt{2s'}\,\dd s'\dd u .
\end{align*}
The substitution $s=s'+u^2/2$ and Fubini's theorem give \eqref{Q}.
\end{proof}

For atoms $m\pm\delta$ on the line, \eqref{JM} with $M(t)=\delta^2V(\delta^2/t)$ becomes
\begin{equation}\label{Jline}
 J(t)=\int_0^\infty\ee^{-ts}f(\delta^2s)\dd s,\qquad f=1-g .
\end{equation}

\subsection*{General covariance}
Let $\delta=(x_1-x_2)/2\in\R^d$, $S_t=\Sigma+tI$, and
\[
 \gamma(t)=\delta^{\mathsf T}S_t^{-1}\delta,\qquad \tau(t)=1/\gamma(t).
\]
Up to a translation the law at time $t$ is that of $B\delta+S_t^{1/2}Z$. Its density $\rho$ satisfies
\[
 \nabla^2\log\rho=-S_t^{-1}+\Var(B\mid\cdot)\,S_t^{-1}\delta\delta^{\mathsf T}S_t^{-1},
\]
and the posterior law of $B$ depends on the observation only through $\delta^{\mathsf T}S_t^{-1}(B\delta+S_t^{1/2}Z)\gamma^{-1/2}$, which has the law of $\sqrt\gamma B+N(0,1)$. Since $\gamma'=-|S_t^{-1}\delta|^2$ and $\tau'=\gamma^{-2}|S_t^{-1}\delta|^2$,
\begin{equation}\label{Jgen}
 J(t)=\tr S_t^{-1}-|S_t^{-1}\delta|^2V(\gamma)=\tr S_t^{-1}-\tau'(t)\,\tau(t)^{-2}V(1/\tau(t)).
\end{equation}

\begin{lemma}\label{lem:tau}
For every $s\ge0$ the function $\tau'(t)\ee^{-s\tau(t)}$ is completely monotone on $(0,\infty)$, and
\begin{equation}\label{logtau}
 \frac{\tau'}{\tau}=\tr S_t^{-1}-\tr(\Sigma_\perp+t)^{-1}.
\end{equation}
\end{lemma}
\begin{proof}
In an eigenbasis of $\Sigma$, $\gamma(t)=\sum_i\delta_i^2/(\sigma_i+t)$. This is a decreasing rational function with simple poles in $(-\infty,0]$ and one simple zero $-b_i$ between consecutive poles, so
\[
 \tau(t)=\frac{t+c}{|\delta|^2}-\sum_i\frac{c_i}{t+b_i},\qquad c_i=-\frac1{\gamma'(-b_i)}>0,\quad b_i\ge0 .
\]
Hence $\tau'(t)=|\delta|^{-2}+\sum_ic_i(t+b_i)^{-2}$ is completely monotone. So is $\ee^{-s\tau}$, because $\tau>0$ and $\tau'$ is completely monotone \cite[Thm.~3.7]{SSV}, and so is the product. By Cramer's rule $\gamma=|\delta|^2\det(\Sigma_\perp+t)/\det(\Sigma+t)$, and $\tau'/\tau=-\gamma'/\gamma$ gives \eqref{logtau}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:two}]
By \eqref{Jgen} and \eqref{Q},
\[
 J(t)=\tr S_t^{-1}-\int_0^\infty\tau'(t)\ee^{-s\tau(t)}g(s)\dd s .
\]
Put $T_k(s,t)=(-1)^k\partial_t^k[\tau'(t)\ee^{-s\tau(t)}]\ge0$. Differentiation under the integral gives
\[
 \Bigl|(-1)^kJ^{(k)}(t)-k!\tr S_t^{-k-1}\Bigr|\le\int_0^\infty T_k|g|\dd s<\sqrt P\int_0^\infty T_k\dd s=\sqrt P\,(-1)^k\partial_t^k\frac{\tau'}{\tau},
\]
where the strict inequality uses $|g|<\sqrt P$ and $\int T_k\dd s>0$. With \eqref{logtau} this is \eqref{two-band}. On the line with $\Sigma=0$ the last trace is absent and $1\mp2\sqrt{pq}=(\sqrt p\mp\sqrt q)^2$.

For the sharpness of \eqref{two-line} let the atoms be $m\pm\delta$ and let $G_k$ have the Gamma law with density $s^k\ee^{-s}/k!$. By \eqref{Jline} and \eqref{ak}, $a_k(t)=\E f(\delta^2G_k/t)$. Here $R=\delta\sqrt{2G_k/t}$ is within $O(\delta/\sqrt t)$ of $\delta\sqrt{2k/t}$ in probability. Let $t\to\infty$ and $k/t\to\infty$ so that $\delta\sqrt{2k/t}\to\pm\frac\pi2$ modulo $2\pi$. Since $f=1-\sqrt P\sin R+o(1)$ is bounded, $a_k(t)\to1\mp\sqrt P$.
\end{proof}

\section{Every order beyond the second}\label{sec:orders}

Let $\Pr(X=1)=p<\frac12$ and $\Pr(X=-1)=q$. Then $\Var X=P$ and $\lambda>0$ in \eqref{Plam}. Put $w=1/t$,
\[
 \Delta(t)=J(t)-\frac1{t+P},\qquad \Lambda(u)=\frac1{1+\ee^{-2u}},\qquad H(w)=\E\,\Lambda\bigl(w-\lambda+\sqrt w\,Z\bigr).
\]
The inequality \eqref{McK} of order $k+1$ at time $t$ is $(-1)^k\Delta^{(k)}(t)\ge0$.

\begin{lemma}\label{lem:rare}
$\displaystyle\Delta(t)=4p\,w^2\Bigl[H(w)-\frac{p(1+4qw)}{1+Pw}\Bigr].$
\end{lemma}
\begin{proof}
Let $\varpi$ be the posterior probability of $B=1$ given $\sqrt wB+Z$. Then $V(w)=4\E[\varpi(1-\varpi)]=4p\,\E[1-\varpi\mid B=1]$. Given $B=1$,
\[
 \log\frac{\varpi}{1-\varpi}=\log\frac pq+2\sqrt w(\sqrt w+Z)=2\bigl(w-\lambda+\sqrt wZ\bigr),
\]
so $V(w)=4p(1-H(w))$. By \eqref{JM}, $J=w-w^2V(w)$. Hence $\Delta=w^2[\frac P{1+Pw}-4p+4pH(w)]$, and $\frac P{1+Pw}-4p=-4p\,\frac{p+Pw}{1+Pw}$ with $P=4pq$.
\end{proof}

The function $H(w)$ is the mean posterior probability of the rare atom when it is the true value. It rises from $0$ to $1$ around $w=\lambda$ on the scale $\sqrt\lambda$. Let $\Phi$ be the standard normal distribution function, $\varphi=\Phi'$, and let $\He_j$ be the Hermite polynomials, $\Phi^{(k)}=(-1)^{k-1}\He_{k-1}\varphi$.

\begin{proposition}\label{prop:limit}
Let $k\ge0$ and $x\in\R$, and let $p\to0$ with $w=\lambda+x\sqrt\lambda$. Then
\[
 \frac{(-1)^k\Delta^{(k)}(1/w)}{4p\,\lambda^{2+3k/2}}\longrightarrow\Phi^{(k)}(x).
\]
\end{proposition}
\begin{proof}
Integration by parts gives
\[
 H(w)=\int_{-\infty}^\infty\Lambda'(v)\,\Phi\bigl(\zeta_v(w)\bigr)\dd v,\qquad \zeta_v(w)=\frac{w-\lambda-v}{\sqrt w}.
\]
For $w=\lambda+x\sqrt\lambda$ we have $\zeta_v\to x$, $\sqrt\lambda\,\zeta_v'\to1$ and $\lambda^{i/2}\zeta_v^{(i)}\to0$ for $i\ge2$. All these quantities are at most $C(1+|v|)$ for large $\lambda$. Since $\Lambda'(v)=\frac12\sech^2v$, dominated convergence gives
\begin{equation}\label{Hj}
 \lambda^{j/2}H^{(j)}(w)\to\Phi^{(j)}(x)\qquad(j\ge0).
\end{equation}
From $\frac{\mathrm d}{\mathrm dt}=-w^2\frac{\mathrm d}{\mathrm dw}$ we get, for every smooth $F$,
\[
 (-1)^k\frac{\mathrm d^k}{\mathrm dt^k}\bigl[w^2F(w)\bigr]=\Bigl(w^2\frac{\mathrm d}{\mathrm dw}\Bigr)^k\bigl[w^2F\bigr]=w^{2k+2}F^{(k)}(w)+\sum_{j<k}c_{k,j}\,w^{k+2+j}F^{(j)}(w).
\]
For $F=H$ the terms are of order $\lambda^{k+2+j/2}$ by \eqref{Hj}, and $j=k$ dominates. For $F(w)=p(1+4qw)/(1+Pw)$ all terms are $O(p\lambda^{2k+3})$, and $p\le\ee^{-2\lambda}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:orders}]
For $k\ge2$ the polynomial $\He_{k-1}$ has a real simple zero, so $\Phi^{(k)}(x)<0$ for some $x$. By Proposition~\ref{prop:limit}, $(-1)^k\Delta^{(k)}(1/w)<0$ for this $x$ and all small $p$. Scaling gives the statement for all positions of the two atoms. The three numerical values are computed from Lemma~\ref{lem:rare} in ball arithmetic by the program \texttt{orders.py} (Appendix~\ref{app:cert}).
\end{proof}

For $k=1$ the limit is $\varphi(x)>0$, in agreement with McKean's theorem at order two. For $n=3$ the limit is $-x\varphi(x)$, with minimum $-\varphi(1)$ at $x=1$.

Let $p_n$ be the supremum of the $p$ for which the inequality of order $n$ fails at some time. At $p=p_n$ the function $(-1)^{n-1}\Delta^{(n-1)}$ has a double zero, which is found by solving $\Delta^{(n-1)}(t)=\Delta^{(n)}(t)=0$.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}rll@{\qquad\qquad}rll@{}}
\toprule
$n$ & $p_n$ & $t$ & $n$ & $p_n$ & $t$\\
\midrule
3 & $2.7008\cdot10^{-46}$ & $0.01579$ & 10 & $2.9592\cdot10^{-7}$ & $0.1927$\\
4 & $5.8249\cdot10^{-19}$ & $0.04085$ & 11 & $5.8932\cdot10^{-7}$ & $0.2175$\\
5 & $7.0284\cdot10^{-13}$ & $0.06664$ & 13 & $1.5442\cdot10^{-6}$ & $0.2668$\\
6 & $2.2615\cdot10^{-10}$ & $0.09227$ & 17 & $4.6166\cdot10^{-6}$ & $0.3649$\\
7 & $4.9317\cdot10^{-9}$ & $0.1177$ & 21 & $8.4435\cdot10^{-6}$ & $0.4624$\\
8 & $3.2900\cdot10^{-8}$ & $0.1428$ & 31 & $1.7841\cdot10^{-5}$ & $0.7052$\\
9 & $1.1822\cdot10^{-7}$ & $0.1678$ & 41 & $2.5355\cdot10^{-5}$ & $0.9473$\\
\bottomrule
\end{tabular}
\caption{Numerical thresholds for atoms at $\pm1$. The inequality of order $n$ fails at some time for $p<p_n$, and $t$ is the time of the double zero at $p=p_n$. The supremum over all orders is $p_*=6.7214\cdot10^{-5}$ (Theorem~\ref{thm:mckean}).}
\label{tab:pn}
\end{table}

\section{McKean's inequality for two atoms}\label{sec:mckean}

By scaling and Lemma~\ref{lem:continue} we may take atoms at $\pm1$ and no extra noise. The Gaussian of the same variance has Fisher information $1/(t+P)=\int_0^\infty\ee^{-ts}\ee^{-Ps}\dd s$, so by \eqref{Jline} the inequalities \eqref{McK} of all orders and at all times are equivalent to
\begin{equation}\label{D}
 D(s):=1-\ee^{-Ps}-g(s)\ge0\qquad\text{for all }s>0 .
\end{equation}

\begin{proposition}\label{prop:lamstar}
There is a number
\[
 \lambda_*=4.80378088621484935969\ldots
\]
such that $D(s)>0$ for all $s>0$ if\/ $0\le\lambda<\lambda_*$, and $D(s)<0$ for some $s$ if $\lambda>\lambda_*$. For $\lambda=\lambda_*$ we have $D\ge0$, with equality only at $s=0$ and at $R=\sqrt{2s}=9.1050829336\ldots$
\end{proposition}

With $\sech^2\lambda_*=4p_*(1-p_*)$ this gives the value of $p_*$ in Theorem~\ref{thm:mckean}. Figure~\ref{fig:defect} shows the point of contact.

\begin{figure}[ht]
\centering
\input{fig_defect.tex}
\caption{The function $D$ of \eqref{D} for three weights. At $p=p_*$ it touches zero once.}
\label{fig:defect}
\end{figure}

\subsection*{A form without cancellation}
Averaging over $u\mapsto-u$ in \eqref{g} replaces $\sech(u+\lambda)$ by $\sqrt P\cosh u/(1+P\sinh^2u)$. Moreover, comparing Laplace transforms,
\begin{equation}\label{coshL}
 \frac1\pi\int_{-R}^R\sin\sqrt{R^2-u^2}\,\cosh(\kappa u)\dd u=\sum_{i\ge0}\frac{((\kappa^2-1)/2)^i\,s^{i+1}}{i!\,(i+1)!},
\end{equation}
which equals $s$ for $\kappa=1$. Hence $D=P^2K$ with
\begin{equation}\label{K}
 K=\frac1\pi\int_{-R}^R\sin\sqrt{R^2-u^2}\;\frac{\cosh u\,\sinh^2u}{1+P\sinh^2u}\dd u-s^2\,\frac{\ee^{-Ps}-1+Ps}{(Ps)^2},\qquad s=\frac{R^2}2 .
\end{equation}

\begin{proof}[Proof of Proposition~\ref{prop:lamstar}]
We regard $D$ and $K$ as functions of $R>0$ and $\lambda\ge0$.

\emph{Step 1: $0<R\le12$ and $0\le\lambda\le4.80$.} Here $K>0$. For $R\le\frac12$ and every $\lambda\ge0$ this follows from an expansion of \eqref{K} in powers of $s$ with rational coefficients, and for $\frac12\le R\le12$ from a subdivision into $14\,964$ rectangles. Both are carried out in ball arithmetic (Appendix~\ref{app:cert}).

\emph{Step 2: $R\ge12$ and $0\le\lambda\le4.81$.} Since $\int_x^\infty\sech=2\arctan\ee^{-x}$ and $x\mapsto\arctan\ee^{-x}$ is convex for $x\ge0$,
\begin{align*}
 \frac g{\sqrt P}\le\frac1\pi\int_{-R}^R\sech(u+\lambda)\dd u&=1-\frac2\pi\bigl(\arctan\ee^{-R-\lambda}+\arctan\ee^{-R+\lambda}\bigr)\\
 &\le1-\frac4\pi\arctan\ee^{-R}.
\end{align*}
Let $x=\sqrt P$. If $x\le0.95$, then $D\ge1-\ee^{-72x^2}-x$. On $[\sech4.81,0.95]$ this function of $x$ first increases and then decreases, and it is at least $0.0026$ at both ends. If $x\ge0.95$, then $D\ge\frac4\pi x\arctan\ee^{-R}-\ee^{-PR^2/2}\ge0.95\,\ee^{-R}-\ee^{-0.45R^2}>0$, because $\arctan y\ge\frac\pi4y$ on $[0,1]$.

\emph{Step 3: $4.80\le\lambda\le4.81$.} Ball arithmetic gives $K>0$ for $R\in[\frac12,8.8]\cup[9.45,12]$, and on the window $[8.8,9.45]$
\[
 \partial_R^2K>0,\qquad \partial_PK>0 .
\]
Since $P$ decreases in $\lambda$, the minimum of $K$ over the window is attained at one point and is strictly decreasing in $\lambda$. It is positive at $\lambda=4.80$ by Step~1 and negative at $\lambda=4.81$ by Step~4, so it vanishes for exactly one $\lambda_*$. The equations $K=\partial_RK=0$ determine $\lambda_*$ and the point of contact, and a certified change of sign gives the digits stated.

\emph{Step 4: $4.81\le\lambda\le8$.} Ball arithmetic on $331$ intervals of $\lambda$ gives for each of them a value of $R$ with $K<0$.

\emph{Step 5: $\lambda\ge8$.} Choose $A\in[2\lambda,2\lambda+2\pi)$ with $A\equiv\frac\pi2$ modulo $2\pi$, and let $R^2=\lambda^2+A^2$. In \eqref{g} put $u=-\lambda+v$ and $\beta(v)=\sqrt{R^2-(v-\lambda)^2}$. Then $\beta(0)=A$, $\beta'(0)=\lambda/A$ and $\beta''=-R^2/\beta^3$. For $|v|\le\lambda/2$ we have $\beta(v)^2\ge A^2-\frac54\lambda^2\ge\frac{11}{16}A^2$ and $R^2\le\frac54A^2$, so $|\beta''|\le2.2/A\le1.1/\lambda$ and
\[
 \sin\beta(v)\ge\cos\frac{\lambda v}A-\frac{0.55\,v^2}\lambda .
\]
We use $\int v^2\sech v\dd v=\frac{\pi^3}4$, $\frac1\pi\int\cos(\kappa v)\sech v\dd v=\sech\frac{\pi\kappa}2\ge\sech\frac\pi4>0.754$ for $0\le\kappa\le\frac12$, and $\int_{|v|>\lambda/2}\sech v\dd v\le4\ee^{-\lambda/2}$. They give
\[
 \frac g{\sqrt P}\ge0.754-\frac{1.36}\lambda-\frac8\pi\ee^{-\lambda/2}\ge0.53 .
\]
On the other hand $(1-\ee^{-PR^2/2})/\sqrt P\le\frac12\sqrt PR^2\le\ee^{-\lambda}(\lambda^2+(2\lambda+2\pi)^2)\le0.19$ for $\lambda\ge8$. Hence $D<0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:mckean}]
The first statement is Proposition~\ref{prop:lamstar} with \eqref{D}. For the second, let $C=\Sigma+P\delta\delta^{\mathsf T}$ be the covariance of $X+N(0,\Sigma)$ in the notation of Section~\ref{sec:two}. Since $\det(C+t)=\det(\Sigma+t)(1+P\gamma)=\det(\Sigma+t)(\tau+P)/\tau$,
\[
 \tr(C+t)^{-1}=\tr S_t^{-1}+\frac{\tau'}{\tau+P}-\frac{\tau'}\tau .
\]
Together with \eqref{Jgen} and \eqref{Q},
\[
 J(t)-\tr(C+t)^{-1}=\int_0^\infty\tau'(t)\ee^{-s\tau(t)}\bigl(1-\ee^{-Ps}-g(s)\bigr)\dd s=\int_0^\infty\tau'(t)\ee^{-s\tau(t)}D(s)\dd s .
\]
For $p\ge p_*$ we have $D\ge0$, and the right side is completely monotone by Lemma~\ref{lem:tau}.
\end{proof}

\section{Three atoms on a line}\label{sec:three}

Let $X$ have atoms $x_1<\dots<x_m$ on a line, $m\ge3$, with weights $p_j>0$. The function $M$ of \eqref{JM} is the same in every dimension, since the posterior covariance acts only along the line. We may therefore compute on $\R$ and keep $J(t)=d/t-M(t)/t^2$. Put
\[
 \mathcal V(w)=M(1/w),\qquad w>0 .
\]
We show first that complete monotonicity restricts $\mathcal V$ on vertical lines, then compute $\mathcal V$ there.

\subsection*{A necessary condition}

\begin{lemma}\label{lem:necessary}
Suppose that $J$ is completely monotone. Then $\mathcal V$ extends to an analytic function on $\{\Real w>0\}$, and for all $c>0$ and $a>0$
\[
 \int_T^{2T}\mathcal V(c+\ii\eta)\,\ee^{\ii a\eta}\dd\eta=O(\sqrt T)\qquad(T\to\infty).
\]
\end{lemma}
\begin{proof}
Let $J(t)=\int\ee^{-ts}\mu(\!\dd s)$ with $\mu\ge0$. From $J(t)\le d/t$ we get
\begin{equation}\label{mu}
 \mu([0,s])\le\ee J(1/s)\le\ee d\,s\qquad(s>0).
\end{equation}
The integral converges for $\Real t>0$, so $\mathcal V(w)=d/w-w^{-2}J(1/w)$ extends to $\Real w>0$. The term $d/w$ contributes $O(1)$. The other term contributes $-\int\kappa(s)\mu(\!\dd s)$ with
\[
 \kappa(s)=\int_T^{2T}w^{-2}\ee^{-sc/|w|^2}\,\ee^{\ii\psi(\eta)}\dd\eta,\qquad \psi(\eta)=a\eta+\frac{s\eta}{c^2+\eta^2},\qquad w=c+\ii\eta .
\]
The amplitude and its total variation on $[T,2T]$ are at most $CT^{-2}(1+sT^{-2})\ee^{-c's/T^2}$ with $c'=c/5$ for large $T$. The phase satisfies
\[
 \psi'(\eta)\ge a-\frac s{\eta^2},\qquad \psi''(\eta)=\frac{2s\eta(\eta^2-3c^2)}{(c^2+\eta^2)^3}\ge\frac s{9T^3}\qquad(T\ge3c).
\]
If $s\le aT^2/2$, then $\psi'\ge a/2$ is monotone, and van der Corput's lemma \cite[Ch.~VIII]{Stein} gives $|\kappa(s)|\le CT^{-2}$. If $s>aT^2/2$, the second derivative test gives
\[
 |\kappa(s)|\le C\,T^{-2}\Bigl(\frac s{T^3}\Bigr)^{-1/2}\Bigl(1+\frac s{T^2}\Bigr)\ee^{-c's/T^2}\le C'\,T^{-3/2}\ee^{-c's/2T^2}.
\]
By \eqref{mu}, $\int|\kappa|\dd\mu\le C T^{-2}\cdot T^2+C'T^{-3/2}\cdot T^2=O(\sqrt T)$.
\end{proof}

\subsection*{Expansion in the cell of one atom}
Let $\omega_j(y)=\ee^{-w(y-x_j)^2/2}$. By \eqref{Mfinite},
\begin{equation}\label{Vint}
 \mathcal V(w)=\Bigl(\frac w{2\pi}\Bigr)^{1/2}\int\frac{\mathsf N(y)}{\mathsf D(y)}\dd y,\qquad \mathsf D=\sum_jp_j\omega_j,\quad \mathsf N=\sum_{i<j}p_ip_j(x_i-x_j)^2\omega_i\omega_j .
\end{equation}
Fix $k$ and put $d_l=x_l-x_k$ and $E_l=p_l\omega_l/(p_k\omega_k)$ for $l\ne k$. Since $\mathsf N/\mathsf D$ is the density times the posterior variance,
\[
 \frac{\mathsf N}{\mathsf D}=p_k\omega_k\Bigl[\sum_ld_l^2E_l-\frac{(\sum_ld_lE_l)^2}{1+\sum_lE_l}\Bigr].
\]
For $\sum_l|E_l|<1$ we expand in powers $E^n=\prod_lE_l^{n_l}$, $n\in\mathbb N^{m-1}$. The coefficient of $E^n$ in $(\sum d_lE_l)^2(\sum E_l)^{r}$ with $|n|=r+2$ is $\frac{r!}{n!}[(\sum n_ld_l)^2-\sum n_ld_l^2]$. Hence
\begin{equation}\label{expand}
 \frac{\mathsf N}{\mathsf D}=p_k\omega_k\sum_{|n|\ge1}f_nE^n,\qquad f_n=(-1)^{|n|}\frac{(|n|-2)!}{n!}V_n\ \ (|n|\ge2),
\end{equation}
and $f_n=d_l^2$ if $n$ is the $l$-th unit vector, where
\begin{equation}\label{Vn}
 V_n=\sum_ln_ld_l^2-\sigma_n^2,\qquad \sigma_n=\sum_ln_ld_l .
\end{equation}
Completing the square,
\begin{equation}\label{square}
 p_k\omega_kE^n=c_n\,\ee^{-V_nw/2}\,\ee^{-w(y-x_k-\sigma_n)^2/2},\qquad c_n=p_k\prod_l\Bigl(\frac{p_l}{p_k}\Bigr)^{n_l}.
\end{equation}
Each term has one saddle point $x_k+\sigma_n$ on the real line.

Let $m_k=\frac12(x_k+x_{k+1})$ for $1\le k<m$, $m_0=-\infty$ and $m_m=\infty$. We call $(m_{k-1},m_k)$ the \emph{cell} of $x_k$, and put $\theta_n=1$, $\frac12$ or $0$ according to whether $x_k+\sigma_n$ lies in the cell, at one of its end points, or outside its closure.

\begin{lemma}\label{lem:Vpos}
If $|n|\ge2$ and $x_k+\sigma_n$ lies in the closed cell of $x_k$, then $V_n\ge\frac12\sum_ln_ld_l^2>0$, and $1<k<m$.
\end{lemma}
\begin{proof}
Points of the closed cell are at least as close to $x_k$ as to $x_l$, that is, $d_l\sigma_n\le\frac12d_l^2$. Hence $\sigma_n^2=\sum n_ld_l\sigma_n\le\frac12\sum n_ld_l^2$. If $k=1$, then all $d_l\ge x_2-x_1$ and $x_1+\sigma_n>m_1$. The case $k=m$ is symmetric.
\end{proof}

\begin{proposition}[Behaviour on vertical lines]\label{prop:vertical}
There is $c_0$ such that $\mathcal V$ extends analytically to $\{\Real w\ge c_0\}$, and for every fixed $c\ge c_0$
\begin{equation}\label{vertical}
 \mathcal V(c+\ii\eta)=\sum_VC(V)\,\ee^{-V(c+\ii\eta)/2}+o(1)\qquad(\eta\to\infty),
\end{equation}
where the series converges absolutely and
\begin{equation}\label{CV}
 C(V)=\sum_{1<k<m}\ \sum_{|n|\ge2,\ V_n=V}\theta_n\,(-1)^{|n|}\frac{(|n|-2)!}{n!}\,V\,c_n .
\end{equation}
\end{proposition}

\begin{figure}[t]
\centering
\input{fig_contour.tex}
\caption{The plane of complex $y$ for atoms $x_1,x_2,x_3=-1,0,1.6$ with weights $\frac3{10},\frac4{10},\frac3{10}$ at $w=6+60\ii$. The vertical axis is $\Imag y$, stretched by $\Imag w/\Real w$. Dots: zeros of $\mathsf D$. They lie where two neighbouring atoms have equal modulus. Violet: the contour $\Gamma_w$, which crosses each line of zeros between two of them. Diamonds: the first three saddle points $x_2+\sigma_n$ in the cell $(m_1,m_2)$. Their terms $\ee^{-V_nw/2}$ survive in \eqref{vertical}. The outer cells contain no saddle point.}
\label{fig:contour}
\end{figure}

\begin{proof}
\emph{The contour.} Let $g_k=x_{k+1}-x_k$ and $r_0=\log8$. Near $m_k$ the two dominant terms satisfy
\[
 \frac{p_{k+1}\omega_{k+1}}{p_k\omega_k}=\ee^{wg_k(y-y_k)},\qquad y_k=y_k(w)=m_k+\frac{\log(p_k/p_{k+1})}{wg_k}.
\]
Let $y_k^\pm=y_k\pm r_0/(wg_k)$, and let $\Gamma_w$ consist of the horizontal ray from $-\infty$ to $y_1^-$, the segments $[y_k^-,y_k^+]$ (walls) and $[y_k^+,y_{k+1}^-]$ (inner segments) in order, and the horizontal ray from $y_{m-1}^+$ to $+\infty$ (Figure~\ref{fig:contour}). For real $w\ge c_0$ and $c_0$ large, $\Gamma_w=\R$.

\emph{Bounds on $\Gamma_w$.} On the $k$-th wall $y=y_k+r/(wg_k)$ with $|r|\le r_0$, and $p_{k+1}\omega_{k+1}/(p_k\omega_k)=\ee^r>0$. For $l\ne k,k+1$,
\[
 \log\Bigl|\frac{\omega_l}{\omega_k}\Bigr|=\Real\Bigl[w(x_l-x_k)\Bigl(y-\frac{x_l+x_k}2\Bigr)\Bigr]=\frac c2(x_l-x_k)(x_{k+1}-x_l)+O(1),\qquad c=\Real w,
\]
where $O(1)$ does not depend on $w$. The product is negative. So for $c\ge c_0$ the sum of $|p_l\omega_l/(p_k\omega_k)|$ over $l\ne k,k+1$ is at most $\frac18$ on the wall, and $|\mathsf D|\ge\frac12p_k|\omega_k|(1+\ee^r)$.

On an inner segment in the cell of $x_k$ each $|E_l|$ is the exponential of a real-affine function of $y$, hence $\sum_l|E_l|$ is convex along the segment. At the two ends it is at most $\frac18+\frac18$ by the bounds on the walls. So
\begin{equation}\label{quarter}
 \sum_{l\ne k}|E_l|\le\tfrac14\qquad\text{on the inner segments and on the two rays},
\end{equation}
because along the rays every $|E_l|$ decreases towards infinity. In particular $\mathsf D\ne0$ on $\Gamma_w$ for $\Real w\ge c_0$. The contour depends continuously on $w$, so the integral \eqref{Vint} over $\Gamma_w$ is analytic there and is the analytic continuation of $\mathcal V$.

\emph{Walls.} On a wall $|\omega_k|$ and $|\mathsf N/\mathsf D|$ are bounded uniformly in $\eta$, and the length is $2r_0/(g_k|w|)$. With the factor $|w|^{1/2}$ the walls contribute $O(|w|^{-1/2})$.

\emph{Cells.} Let $[A_k,B_k]$ be the segment or ray in the cell of $x_k$. By \eqref{quarter}, \eqref{expand} and \eqref{square} its contribution is
\[
 \sum_{|n|\ge1}f_nc_n\ee^{-V_nw/2}I_n,\qquad I_n=\Bigl(\frac w{2\pi}\Bigr)^{1/2}\int_{A_k}^{B_k}\ee^{-w(y-x_k-\sigma_n)^2/2}\dd y=\tfrac12\bigl[\erf z_B-\erf z_A\bigr],
\]
with $z_B=\sqrt{w/2}\,(B_k-x_k-\sigma_n)$ and the same for $A_k$. Here $B_k=m_k+O(1/\eta)$. If $x_k+\sigma_n\ne m_k$, then $|z_B|\to\infty$ while $\Real z_B^2$ stays bounded below, so $\erf z_B\to\operatorname{sgn}(m_k-x_k-\sigma_n)$. If $x_k+\sigma_n=m_k$, then $z_B=O(\eta^{-1/2})$ and $\erf z_B\to0$. Therefore $I_n\to\theta_n$.

It remains to exchange the limit and the sum. We have $|\erfc z|\le|\ee^{-z^2}|$ for $\Real z\ge0$, and $c_n\ee^{-V_nw/2}\ee^{-z_B^2}=p_k\omega_k(B_k)E(B_k)^n$. Hence
\[
 |f_nc_n\ee^{-V_nw/2}I_n|\le|f_n|c_n\ee^{-cV_n/2}\mathbf 1_n+\tfrac12|f_n|\sum_{y\in\{A_k,B_k\}}p_k|\omega_k(y)|\,|E(y)^n|,
\]
where $\mathbf 1_n=1$ if $\Real z_A<0\le\Real z_B$ and $\mathbf 1_n=0$ otherwise. From $|V_n|\le|n|^2\max d_l^2$ we get $|f_n|\le2\max d_l^2\,|n|!/n!$. By \eqref{quarter} $\sum_{|n|=r}\frac{r!}{n!}|E(y)^n|\le4^{-r}$ at $y=A_k,B_k$, so the sum over $n$ of the second part is at most $C\sum_r4^{-r}$, uniformly in $\eta$. If $\mathbf 1_n=1$, then $x_k+\sigma_n$ is within $O(1/\eta)$ of the closed cell, and the proof of Lemma~\ref{lem:Vpos} gives $V_n\ge\frac14|n|\min g_i^2$ for large $\eta$. So the first part is at most $C\frac{|n|!}{n!}\bigl(\max\frac{p_l}{p_k}\bigr)^{|n|}\ee^{-c|n|\min g_i^2/8}$, which is summable for $c\ge c_0$. By dominated convergence the cell contributes $\sum_n\theta_nf_nc_n\ee^{-V_nw/2}+o(1)$. The terms with $|n|=1$ have $x_k+\sigma_n=x_l$ and $\theta_n=0$. The outer cells contribute $o(1)$ by Lemma~\ref{lem:Vpos}. This is \eqref{vertical}.
\end{proof}

\begin{corollary}\label{cor:CV}
If $C(V)\ne0$ for some $V>0$, then $J$ is not completely monotone.
\end{corollary}
\begin{proof}
Let $c\ge c_0$ and $a=V/2$. By \eqref{vertical} and absolute convergence, $\frac1T\int_T^{2T}\mathcal V(c+\ii\eta)\ee^{\ii a\eta}\dd\eta\to C(V)\ee^{-cV/2}\ne0$, against Lemma~\ref{lem:necessary}.
\end{proof}

\begin{remark}
In the time variable a term $C(V)\ee^{-Vw/2}$ of $\mathcal V$ becomes a term $-C(V)t^{-2}\ee^{-V/2t}$ of $J$. This is the Laplace transform of $-C(V)\frac R{\sqrt V}\mathcal J_1(R\sqrt V)$ with $R=\sqrt{2s}$ and the Bessel function $\mathcal J_1$, an oscillation with frequency $\sqrt V$ whose amplitude grows like $R^{1/2}$. The walls correspond to bounded oscillations such as $2\sqrt{pq}\sin R$ in Proposition~\ref{prop:g}. Two atoms have one wall and no inner cell.
\end{remark}

\subsection*{The frequencies are distinct}

\begin{lemma}\label{lem:distinct}
Let $x_1<x_2<x_3$ with $a=x_2-x_1$ and $b=x_3-x_2$. For the atom $x_2$ write $n=(i,j)$ with $i$ copies of $x_1$ and $j$ copies of $x_3$, so that
\[
 \sigma=jb-ia,\qquad V=ia^2+jb^2-\sigma^2 .
\]
Let $\mathcal A$ be the set of\/ $(i,j)$ with $i+j\ge2$ and $-\frac a2\le\sigma\le\frac b2$. Then $\mathcal A$ is not empty, and $V$ takes different values at different points of $\mathcal A$.
\end{lemma}
\begin{proof}
By reflection let $a\le b$. The condition for $(i,1)$ is $\frac b{2a}\le i\le\frac ba+\frac12$. This interval has length at least $1$, so it contains an integer $i\ge1$.

Let $(i,j),(i',j')\in\mathcal A$ have the same $V$. Put $\alpha=i-i'$, $\beta=j-j'$ and $T=\sigma+\sigma'$. Then $\sigma-\sigma'=b\beta-a\alpha$ and
\[
 0=V-V'=a^2\alpha+b^2\beta-(b\beta-a\alpha)T=a\alpha\,(a+T)+b\beta\,(b-T),\qquad -a\le T\le b .
\]
If $T=-a$, then $\sigma=\sigma'=-\frac a2$ and the identity gives $\beta=0$, hence $\alpha=0$. The case $T=b$ is the same. Otherwise both coefficients are positive, so either $\alpha=\beta=0$ or $\alpha$ and $\beta$ have opposite signs. In the second case $|\sigma-\sigma'|=b|\beta|+a|\alpha|\ge a+b$, whereas $\sigma,\sigma'\in[-\frac a2,\frac b2]$ gives $|\sigma-\sigma'|\le\frac{a+b}2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:three}]
\emph{Three atoms.} Only $k=2$ occurs in \eqref{CV}. By Lemma~\ref{lem:distinct} there is $(i,j)\in\mathcal A$, and its value $V>0$ is attained once, so
\[
 C(V)=\theta\,(-1)^{i+j}\,\frac{(i+j-2)!}{i!\,j!}\,V\,p_2\Bigl(\frac{p_1}{p_2}\Bigr)^i\Bigl(\frac{p_3}{p_2}\Bigr)^j\ne0,\qquad \theta\in\{\tfrac12,1\}.
\]
Corollary~\ref{cor:CV} applies.

\emph{(a)} Let the spacing be $\ell$. In the closed cell $[x_k-\frac\ell2,x_k+\frac\ell2]$ the only point $x_k+\sigma_n$ is $x_k$ itself. Then $V_n=\ell^2\sum_ln_l(l-k)^2\ge2\ell^2$, with equality only for one copy of each neighbour. Hence
\[
 C(2\ell^2)=2\ell^2\sum_{1<k<m}\frac{p_{k-1}p_{k+1}}{p_k}>0 .
\]

\emph{(b)} The monomial $c_n=p_k^{1-|n|}\prod_{l\ne k}p_l^{n_l}$ with $|n|\ge2$ has exactly one negative exponent, so it determines $k$ and $n$. By Lemma~\ref{lem:distinct}, applied to $x_k$ and its two neighbours, some $V$ occurs in \eqref{CV}. For this $V$, $C(V)$ is a finite sum of distinct monomials in the weights with nonzero coefficients, that is, a nonzero Laurent polynomial. It is homogeneous of degree one, so it does not vanish identically on the simplex.

Extra noise is covered by Lemma~\ref{lem:continue}.
\end{proof}

\begin{remark}
If all exponents $n$ with $V_n=V$ in \eqref{CV} have $|n|$ of one parity, then all terms of $C(V)$ have the same sign, and $J$ is not completely monotone for any positive weights. For four points with integer gaps up to $60$, five points with gaps up to $24$ and six points with gaps up to $10$ an enumeration in integer arithmetic (\texttt{parity.cpp}) finds such a $V$ in all $293\,365$ cases, counted up to scaling and reflection. For these supports there are no exceptional weights in (b).
\end{remark}

\begin{proof}[Proof of Corollary~\ref{cor:logconcave}]
By \eqref{tweedie} at $t=1$, $(\log p_1)''=-1+\Var(X\mid X_1)$. A variable in $[-1,1]$ has variance at most $1$, with equality only if it takes the values $\pm1$ with equal probability. The posterior law charges three points, so $(\log p_1)''<0$. The second claim is Theorem~\ref{thm:three} with $\sigma^2=1$.
\end{proof}

\section{Explicit orders for three atoms}\label{sec:explicit}

Let $\Pr(X=0)=\varepsilon$ and $\Pr(X=\pm1)=\frac{1-\varepsilon}2$. The substitution $u=y/t$ in \eqref{Mfinite} gives
\begin{equation}\label{three-sym}
 M(t)=\Bigl(\frac t{2\pi}\Bigr)^{1/2}\int_{-\infty}^\infty\ee^{-tu^2/2}\,\frac{A(A+\varepsilon\cosh u)}{\varepsilon+A\cosh u}\dd u,\qquad A=(1-\varepsilon)\ee^{-1/2t}.
\end{equation}

\begin{theorem}\label{thm:ten}
If $\varepsilon=\frac1{400}$, then $a_9(\frac3{32})=-0.5600750224\ldots$, so $h^{(10)}(\frac3{32})>0$ while \eqref{GCM} requires $h^{(10)}\le0$. If $\varepsilon=\frac13$, then $a_{24}(\frac{41}{200})=-0.0156486303\ldots$, so $h^{(25)}(\frac{41}{200})<0$ while \eqref{GCM} requires $h^{(25)}\ge0$.
\end{theorem}
\begin{proof}
The Taylor coefficients of \eqref{three-sym} in $t$ are computed in ball arithmetic by \texttt{orders.py} (Appendix~\ref{app:cert}).
\end{proof}

Figure~\ref{fig:order} shows the first order at which the sign is wrong as a function of $\varepsilon$. It is $10$ for $\varepsilon$ between about $1.3\cdot10^{-5}$ and $1.3\cdot10^{-2}$. A numerical search over all positions and weights of three atoms gives the minima $0.118,\ 0.107,\ 0.100,\ 0.094,\ 0.036$ for $a_4,\dots,a_8$, all at equal gaps. So order $10$ is the first at which we find a wrong sign for three atoms.

\begin{figure}[ht]
\centering
\input{fig_order.tex}
\caption{Atoms $-1,0,1$ with $\Pr(X=0)=\varepsilon$: the smallest $n$ for which $(-1)^{n-1}h^{(n)}$ is negative at some time.}
\label{fig:order}
\end{figure}

\section{The size of the derivatives}\label{sec:size}

\begin{proof}[Proof of \eqref{size}]
Let $n=k+1$ and $p=p_t$. We have $J=\int p_x^2\,p^{-1}\dd x$ and $\partial_tp=\frac12\partial_x^2p$. Expanding $1/p$ in powers of the time increment gives
\[
 J^{(k)}(t)=\sum\frac{(-1)^r\,k!}{2^k\,i!\,j!\,l_1!\cdots l_r!}\int\frac{\partial_x^{2i+1}p}p\cdot\frac{\partial_x^{2j+1}p}p\cdot\prod_{s=1}^r\frac{\partial_x^{2l_s}p}p\;p\dd x .
\]
The sum is over $i,j,r\ge0$ and $l_1,\dots,l_r\ge1$ with $i+j+l_1+\dots+l_r=k$. In every term the orders $m_1,\dots,m_{r+2}$ of the derivatives add up to $2n$. With the Hermite polynomials $\He_m$ and $Z'=(X_t-X)/\sqrt t\sim N(0,1)$,
\[
 \frac{\partial_x^mp}p(x)=(-1)^m\,t^{-m/2}\,\E[\He_m(Z')\mid X_t=x].
\]
H\"older's inequality with the exponents $r_s=2n/m_s$ and the contraction property of conditional expectations bound the integral by $t^{-n}\prod_s\|\He_{m_s}(Z')\|_{r_s}$. By hypercontractivity \cite{Nelson} $\|\He_m(Z')\|_r\le(r-1)^{m/2}\sqrt{m!}$ for $r\ge2$, and for $r\le2$ the norm is at most $\sqrt{m!}$. In both cases
\[
 \|\He_{m_s}(Z')\|_{r_s}\le\Bigl(\frac{2n}{m_s}\Bigr)^{m_s/2}m_s^{m_s/2}=(2n)^{m_s/2},
\]
so each integral is at most $(2n)^n\,t^{-n}$. The sum of the numbers $\frac1{i!\,j!\,l_1!\cdots l_r!}$ is the coefficient of $u^k$ in $\ee^{2u}/(2-\ee^u)$. By Cauchy's estimate on $|u|=\frac12$ it is at most $2^k\,\ee/(2-\sqrt\ee)<8\cdot2^k$. Hence $|J^{(k)}(t)|\le8\,k!\,(2n)^n\,t^{-n}$, and $h^{(n)}=\frac12J^{(k)}$.
\end{proof}

\begin{proof}[Proof of \eqref{size-three}]
In \eqref{three-sym} let $\varepsilon=\frac1{1+\ee^k}$ and $\varrho=\varepsilon/A$. Since $\frac{A+\varepsilon\cosh y}{\varepsilon+A\cosh y}=\varrho+\frac{1-\varrho^2}{\varrho+\cosh y}$,
\[
 M(t)=\varepsilon+\varepsilon\Bigl(\frac1\varrho-\varrho\Bigr)\Bigl(\frac t{2\pi}\Bigr)^{1/2}I(\varrho,t),\qquad I(\varrho,t)=\int_{-\infty}^\infty\frac{\ee^{-ty^2/2}}{\varrho+\cosh y}\dd y .
\]
Put $t_0=\frac1{2k}$, $t=t_0(1-u)$ and $v=\frac{ku}{1-u}$. Then $\varrho=\ee^v$ and $t=\frac1{2(k+v)}$. The left side of \eqref{size-three} is the coefficient of $u^k$ in $t_0J(t)=\frac1{1-u}-\frac{t_0M(t)}{t^2}$, and the coefficient of $u^k$ in a function is $k^k$ times the coefficient of $v^k$ in the same function multiplied by $(1+\frac vk)^{k-1}$. So the left side of \eqref{size-three} is
\begin{equation}\label{Phik}
 1-2\varepsilon\,k^{k+1}\,[v^k]\,\Phi_k(v),\qquad \Phi_k(v)=\Bigl(1+\frac vk\Bigr)^{k+1}\Bigl[1+\frac{\ee^{-v}-\ee^v}{\sqrt{4\pi(k+v)}}\;I(\ee^v,t)\Bigr].
\end{equation}
The function $I(\varrho,t)$ is analytic in $\varrho$ outside $(-\infty,-1]$. It continues analytically across $(-\infty,-1)$, because the path of integration can be moved away from the poles $y=\pm b$, $\varrho=-\cosh b$. At $\varrho=-1$ the two poles pinch the path, and
\[
 I(\varrho,t)-\frac{2\pi\,\ee^{-tb^2/2}}{\sqrt{1-\varrho^2}}
\]
is analytic there. In $|v|\le2\pi$ the point $\varrho=\ee^v=-1$ is reached only at $v=\pm\ii\pi$. So $\Phi_k$ is analytic in the disc $|v|<2\pi$ cut along the segments from $\pm\ii\pi$ to $\pm2\pi\ii$, and it is bounded there uniformly in large $k$. Near $v=\ii\pi$ we have $1-\ee^{2v}=2\pi\ii\,(1-\frac v{\ii\pi})(1+O(v-\ii\pi))$, so $\Phi_k$ is an analytic function plus
\[
 \Bigl(1+\frac vk\Bigr)^{k+1}\frac{2\pi\,\ee^{-tb^2/2}}{\sqrt{4\pi(k+v)}}\cdot\frac{\sqrt{1-\ee^{2v}}}{\ee^v}=\sqrt{\frac\pi k}\,\sqrt{2\pi\ii}\,\Bigl(1-\frac v{\ii\pi}\Bigr)^{1/2}\Bigl(1+O(v-\ii\pi)+O\bigl(\tfrac1k\bigr)\Bigr).
\]
We integrate $\Phi_k(v)v^{-k-1}$ over the circle $|v|=2\pi$ and the two sides of the segments. The circle contributes $O((2\pi)^{-k})$. Since $[x^k](1-x)^{1/2}=-\frac{k^{-3/2}}{2\sqrt\pi}(1+O(\frac1k))$, the segments give
\[
 [v^k]\,\Phi_k=-2\Real\Bigl[\sqrt{\frac\pi k}\,\sqrt{2\pi\ii}\;\frac{k^{-3/2}}{2\sqrt\pi}\,(\ii\pi)^{-k}\Bigr]+O\Bigl(\frac{\pi^{-k}}{k^3}\Bigr)=-\frac{\sqrt{2\pi}}{k^2\pi^k}\Bigl[\cos\Bigl(\frac{k\pi}2-\frac\pi4\Bigr)+O\Bigl(\frac1k\Bigr)\Bigr].
\]
Insert this into \eqref{Phik} with $\varepsilon=\ee^{-k}(1+O(\ee^{-k}))$.
\end{proof}

For $k=20,40,60$ the left side of \eqref{size-three} is $4.765\cdot10^6$, $6.146\cdot10^{25}$ and $3.841\cdot10^{49}$. The quotient by the leading term is $1.091$, $1.039$ and $1.025$.

\section{Regular simplices}\label{sec:simplex}

Let $x_0,\dots,x_d\in\R^d$ be affinely independent, and choose the origin at the centre of the circumscribed sphere, so $|x_j|=\rho$ for all $j$. For $\theta\in\mathbb C^{d+1}$ with $\sum_j\theta_j=1$ put $x_\theta=\sum_j\theta_jx_j$ and
\begin{equation}\label{Vtheta}
 V_\theta=\rho^2-x_\theta\cdot x_\theta=\sum_{i<j}|x_i-x_j|^2\theta_i\theta_j ,
\end{equation}
with the bilinear product. For a set $S$ of $r+1\ge2$ vertices let $\rho_S$ be the circumradius of the face with vertices $x_j$, $j\in S$, and let $\beta_S$ be the barycentric coordinates of its circumcentre. We assume that $\beta_S$ has positive coordinates for every $S$. This holds for the regular simplex, where $\beta_S=(\frac1{r+1},\dots,\frac1{r+1})$, and for acute triangles.

\begin{proposition}[Decomposition over faces]\label{prop:faces}
$J(t)=\int_0^\infty\ee^{-ts}(d-g(s))\dd s$ with $g=\sum_{|S|\ge2}g_S$ and, for $R=\sqrt{2s}$,
\begin{equation}\label{gS}
 g_S(s)=\int_{\sum\kappa_j=0}R\sqrt{V}\,\mathcal J_1\bigl(R\sqrt V\bigr)\prod_{j\in S}\Gamma(-\beta_j-\ii\kappa_j)\,p_j^{\beta_j+\ii\kappa_j}\,\frac{\dd\kappa}{(2\pi)^r},\qquad V=\rho_S^2+|x_\kappa|^2 .
\end{equation}
Here $\mathcal J_\nu$ is the Bessel function, $\beta=\beta_S$, $x_\kappa=\sum_{j\in S}\kappa_jx_j$, and $\dd\kappa$ is Lebesgue measure in any $r$ of the coordinates.
\end{proposition}
\begin{proof}
With $z=y/t$ in \eqref{Mfinite},
\[
 M(t)=\Bigl(\frac t{2\pi}\Bigr)^{d/2}\ee^{-\rho^2/2t}\int_{\R^d}\ee^{-t|z|^2/2}\sum_{k<l}|x_k-x_l|^2\frac{p_kp_l\ee^{(x_k+x_l)\cdot z}}{\sum_jp_j\ee^{x_j\cdot z}}\dd z .
\]
For positive $A_0,\dots,A_d$ and $\alpha_j>0$ with $\sum\alpha_j=1$, writing $\frac1{\sum A_j}=\int_0^\infty\prod_j\ee^{-vA_j}\dd v$ and inverting the Mellin transforms of $\ee^{-vA_1},\dots,\ee^{-vA_d}$,
\[
 \frac1{A_0+\dots+A_d}=\frac1{(2\pi\ii)^d}\int_{\Real\zeta_j=\alpha_j,\ \sum\zeta_j=1}\prod_{j=0}^d\Gamma(\zeta_j)A_j^{-\zeta_j}\dd\zeta .
\]
Take $A_j=p_j\ee^{x_j\cdot z}$ and $\theta_j=\delta_{jk}+\delta_{jl}-\zeta_j$. Then $\sum\theta_j=1$ and $\prod_j\Gamma(\zeta_j)=\theta_k\theta_l\prod_j\Gamma(-\theta_j)$. The Gaussian integral in $z$ gives
\begin{equation}\label{Mkl}
 M(t)=\sum_{k<l}\frac{|x_k-x_l|^2}{(2\pi\ii)^d}\int_{\mathcal C_{kl}}\theta_k\theta_l\,\ee^{-V_\theta/2t}\prod_j\Gamma(-\theta_j)p_j^{\theta_j}\dd\theta ,
\end{equation}
where $\Real\theta_k,\Real\theta_l<1$ and $\Real\theta_j<0$ for the other $j$ on $\mathcal C_{kl}$. All integrals converge absolutely because $|\Gamma(\xi+\ii\kappa)|$ decays like $\ee^{-\pi|\kappa|/2}$ and $\Real V_\theta=\rho^2-|\Real x_\theta|^2+|\Imag x_\theta|^2$.

Now move $\Real\theta_j$ from small negative to small positive values for each $j\ne k,l$. The factor $\Gamma(-\theta_j)$ has a simple pole at $\theta_j=0$ with residue $-1$, so
\[
 \frac1{2\pi\ii}\int_{\Real\theta_j=-\epsilon}=\frac1{2\pi\ii}\int_{\Real\theta_j=\epsilon}+\;[\text{the remaining integrand at }\theta_j=0].
\]
This produces one integral for every face $S\supseteq\{k,l\}$, over $\{\theta_j=0\ (j\notin S),\ \Real\theta_j\in(0,1)\ (j\in S)\}$. The real parts can be moved inside the open simplex without meeting a pole, and we take them equal to $\beta_S$. The sum over the pairs in $S$ replaces $|x_k-x_l|^2\theta_k\theta_l$ by $V_\theta$. For $\theta=\beta_S+\ii\kappa$ we have $x_\theta=x_{\beta_S}+\ii x_\kappa$. The circumcentre $x_{\beta_S}$ is orthogonal to the directions of the face, so $V_\theta=\rho^2-|x_{\beta_S}|^2+|x_\kappa|^2=\rho_S^2+|x_\kappa|^2$. Hence
\[
 M(t)=\sum_{|S|\ge2}\int V\ee^{-V/2t}\prod_{j\in S}\Gamma(-\beta_j-\ii\kappa_j)\,p_j^{\beta_j+\ii\kappa_j}\,\frac{\dd\kappa}{(2\pi)^r}.
\]
Finally $t^{-2}\ee^{-V/2t}=\int_0^\infty\ee^{-ts}\,\frac R{\sqrt V}\mathcal J_1(R\sqrt V)\dd s$, by comparing power series in $V$. Insert this in \eqref{JM}.
\end{proof}

For an edge $S=\{k,l\}$ the same computation with $d=1$ shows that $g_S$ is the density of Section~\ref{sec:two} for two atoms of masses $p_k,p_l$ at distance $2\rho_S$, with total mass $p_k+p_l$. By Proposition~\ref{prop:g},
\begin{equation}\label{edge}
 |g_S|<2\sqrt{p_kp_l},\qquad g_S(s)=2\sqrt{p_kp_l}\,\chi(\rho_SR)\ \text{ if }p_k=p_l,\qquad \chi(Y)=\frac1\pi\int_{-Y}^Y\frac{\sin\sqrt{Y^2-u^2}}{\cosh u}\dd u .
\end{equation}

\begin{lemma}\label{lem:faces}
Let $r\ge2$. Then $\sup_s|g_S(s)|<\infty$, and this supremum tends to $0$ when one weight tends to $1$. As $R\to\infty$,
\[
 g_S=\begin{cases} b_S\,R^{-1/2}\cos(\rho_SR-\frac\pi4)+o(R^{-1/2}) & (r=2),\\ o(R^{-1/2}) & (r\ge3),\end{cases}
\]
with $b_S<0$.
\end{lemma}
\begin{proof}
The linear map $\kappa\mapsto\xi=x_\kappa$ identifies $\{\sum\kappa_j=0\}$ with $\R^r$. In polar coordinates $\xi=\varrho\omega$,
\[
 g_S=\int_0^\infty R\sqrt V\,\mathcal J_1(R\sqrt V)\,\varrho^{r-1}\Psi(\varrho)\dd\varrho,\qquad V=\rho_S^2+\varrho^2,
\]
where $\Psi(\varrho)$ is a positive constant times $\int_{S^{r-1}}\prod_{j\in S}\Gamma(-\beta_j-\ii\kappa_j)p_j^{\beta_j+\ii\kappa_j}\dd\omega$. The function $\Psi$ is smooth and decays exponentially. Since $\mathcal J_0'=-\mathcal J_1$, we have $R\varrho \mathcal J_1(R\sqrt V)\dd\varrho=-\sqrt V\,\mathrm d_\varrho \mathcal J_0(R\sqrt V)$, and integration by parts gives
\begin{equation}\label{byparts}
 g_S=\mathbf 1_{r=2}\,\rho_S^2\Psi(0)\mathcal J_0(\rho_SR)+\int_0^\infty \mathcal J_0\bigl(R\sqrt{\rho_S^2+\varrho^2}\bigr)\frac{\mathrm d}{\mathrm d\varrho}\bigl[V\varrho^{r-2}\Psi(\varrho)\bigr]\dd\varrho .
\end{equation}
With $|\mathcal J_0|\le1$ this is bounded uniformly in $R$. The weights enter $\Psi$ and $\Psi'$ through $\prod_{j\in S}p_j^{\beta_j}$ and at most one factor $\log p_j$. At least $r$ of the weights $p_j$, $j\in S$, tend to $0$ when one weight tends to $1$, and all $\beta_j>0$. So the bound tends to $0$.

Insert $\mathcal J_0(Y)=\sqrt{2/\pi Y}\cos(Y-\frac\pi4)+O(Y^{-3/2})$ in \eqref{byparts}. By the Riemann--Lebesgue lemma the integral is $o(R^{-1/2})$. For $r=2$ the boundary term gives $b_S=\rho_S^2\Psi(0)\sqrt{2/\pi\rho_S}$, and $\Psi(0)$ has the sign of $\prod_{j\in S}\Gamma(-\beta_j)$, a product of three negative numbers.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:simplex}]
\emph{(a)} When one weight tends to $1$, all $\sqrt{p_kp_l}$ tend to $0$. By \eqref{edge} and Lemma~\ref{lem:faces}, $\sup_s|g(s)|\to0$. So $d-g>0$ when the largest weight is close to $1$, and $J$ is completely monotone.

\emph{(b)} Let all weights be $\frac1{d+1}$ and let $\ell$ be the edge length. The $\frac{d(d+1)}2$ edges contribute $d\,\chi(\ell R/2)$. Take $R_\nu$ with $\frac12\ell R_\nu=2\pi\nu+\frac\pi2$. For $Y=2\pi\nu+\frac\pi2$ and $|u|\le Y$ we have $0\le Y-\sqrt{Y^2-u^2}\le u^2/Y$, so $\sin\sqrt{Y^2-u^2}\ge1-u^4/2Y^2$ and $\chi(Y)=1+O(Y^{-2})$. The triangular faces are congruent, with circumradius $\rho_3=\ell/\sqrt3$. By Lemma~\ref{lem:faces}
\[
 d-g(R_\nu^2/2)=-b\,R_\nu^{-1/2}\cos\bigl(\rho_3R_\nu-\tfrac\pi4\bigr)+o(R_\nu^{-1/2}),\qquad b<0 .
\]
The numbers $\rho_3R_\nu=\frac2{\sqrt3}(2\pi\nu+\frac\pi2)$ are equidistributed modulo $2\pi$, because $2/\sqrt3$ is irrational. So the cosine is below $-\frac12$ for infinitely many $\nu$, and $d-g$ is negative there. By uniqueness of the Laplace transform $J$ is not completely monotone.
\end{proof}

\begin{figure}[ht]
\centering
\input{fig_triangle.tex}
\caption{The spectral density $f=2-g$ of the Fisher information for the vertices of an equilateral triangle inscribed in the unit circle. With equal weights $f$ becomes negative. With weights $0.6,0.3,0.1$ it stays above $0.16$ in the range shown, and its lower limit at infinity is $3-(\sum_j\sqrt{p_j})^2=0.315$.}
\label{fig:triangle}
\end{figure}

\section{Entropy power}\label{sec:power}

\begin{proof}[Proof of Theorem~\ref{thm:power}]
Since $h'=J/2$, we have $N'=\frac JdN$ and $N''=\frac Nd\bigl(J'+\frac{J^2}d\bigr)$. The heat equation gives $J'(t)=-\E\|\nabla^2\log p_t(X_t)\|_{\mathrm{HS}}^2$. Write $\mathsf C=\Cov(X\mid X_t)$, so that $M=\E\tr\mathsf C$. By \eqref{tweedie} and \eqref{JM},
\[
 J'=-\frac d{t^2}+\frac{2M}{t^3}-\frac{\E\|\mathsf C\|_{\mathrm{HS}}^2}{t^4},\qquad \frac{J^2}d=\frac d{t^2}-\frac{2M}{t^3}+\frac{M^2}{d\,t^4},
\]
and therefore
\begin{equation}\label{Npp}
 N''(t)=-\frac{N(t)}{d\,t^4}\Bigl(\E\|\mathsf C\|_{\mathrm{HS}}^2-\frac{(\E\tr\mathsf C)^2}d\Bigr)\le0 .
\end{equation}
Equality would force $\mathsf C$ to be a constant multiple of $I$ almost surely. For finite support $\mathsf C\to0$ along a sequence of observations tending to infinity, while $\mathsf C\ne0$ everywhere, so $N''(t)<0$ for every $t>0$. As $t\to0$ the posterior covariance is exponentially small, $\E\tr\mathsf C=O(\ee^{-c/t})$, and $N$ stays bounded. By \eqref{Npp} $N''(t)\to0$. A function that tends to $0$ at $0^+$ and is negative afterwards has a negative derivative somewhere, so $N'''(t)<0$ for some $t>0$. The statement with extra noise follows from Lemma~\ref{lem:continue} applied to $N'$.
\end{proof}

\section{The binary-input Gaussian channel}\label{sec:channel}

Let $B=\pm1$ with $\Pr(B=1)=p$ be sent through $Y=\sqrt\gamma B+Z$. Write $\mathrm{mmse}(\gamma)=V(\gamma)$ for the minimum mean-square error and $I(\gamma)$ for the mutual information in nats. By \cite{GSV}, $I'=\frac12\mathrm{mmse}$.

\begin{theorem}\label{thm:channel}
For $\gamma>0$, with $\lambda=\frac12\log\frac{1-p}p$,
\begin{align}
 \mathrm{mmse}(\gamma)&=2\sqrt{p(1-p)}\int_0^\infty\ee^{-\gamma(1+\kappa^2)/2}\,\frac{\cos(\lambda\kappa)}{\cosh(\pi\kappa/2)}\dd\kappa, \label{mmse}\\
 I(\gamma)&=2\sqrt{p(1-p)}\int_0^\infty\frac{1-\ee^{-\gamma(1+\kappa^2)/2}}{1+\kappa^2}\,\frac{\cos(\lambda\kappa)}{\cosh(\pi\kappa/2)}\dd\kappa . \label{MI}
\end{align}
The function $\mathrm{mmse}$ is completely monotone in $\gamma$ if and only if $p=\frac12$. The capacity of the channel is
\begin{equation}\label{capacity}
 I_{1/2}(\gamma)=\int_0^\infty\frac{1-\ee^{-\gamma(1+\kappa^2)/2}}{(1+\kappa^2)\cosh(\pi\kappa/2)}\dd\kappa ,
\end{equation}
a Bernstein function of the signal-to-noise ratio. The entropy of the mixture $pN(x_1,\Sigma)+(1-p)N(x_2,\Sigma)$ in $\R^d$ with $\Sigma\succ0$ is
\[
 \tfrac12\log\det(2\pi\ee\Sigma)+I(\gamma),\qquad \gamma=\tfrac14(x_1-x_2)^{\mathsf T}\Sigma^{-1}(x_1-x_2).
\]
\end{theorem}
\begin{proof}
The Fourier transform of $\sech$ is $\int\sech(u)\ee^{-\ii\kappa u}\dd u=\pi\sech(\pi\kappa/2)$, so $\sech(u+\lambda)=\int_0^\infty\sech(\pi\kappa/2)\cos(\kappa(u+\lambda))\dd\kappa$. The Gaussian average in Lemma~\ref{lem:V} replaces $\cos(\kappa(u+\lambda))$ by $\ee^{-\gamma\kappa^2/2}\cos(\kappa\lambda)$. This is \eqref{mmse}, and integration in $\gamma$ gives \eqref{MI}. In \eqref{mmse} $\mathrm{mmse}$ is the Laplace transform in $\gamma$ of a function of $\frac{1+\kappa^2}2$ with the sign of $\cos(\lambda\kappa)$, which is nonnegative for all $\kappa$ only if $\lambda=0$. By symmetry and concavity of the mutual information in the input law, the fair input attains the capacity. For the mixture, the entropy is that of $\Sigma^{1/2}Z$ plus the mutual information between $B$ and $B\delta+\Sigma^{1/2}Z$, which depends on $\gamma=\delta^{\mathsf T}\Sigma^{-1}\delta$ only.
\end{proof}

As $\gamma\to\infty$, \eqref{MI} gives an integral for the entropy of a coin, $-p\log p-q\log q=2\sqrt{pq}\int_0^\infty\frac{\cos(\lambda\kappa)\dd\kappa}{(1+\kappa^2)\cosh(\pi\kappa/2)}$. In the noise variable $t=1/\gamma$ the signs alternate for every $p$ by Theorem~\ref{thm:two}. In the signal-to-noise ratio $\gamma$ they alternate only for the fair coin.

\section{An open question}\label{sec:open}

\begin{question}
Which probability measures on the line have a completely monotone Fisher information along the heat flow? Is there one with finite support and more than two atoms?
\end{question}

Gaussians and mixtures of two Gaussians have it, for all means and variances \cite{E2}. Mixtures of three Gaussians with equal variances and distinct means never do.

\appendix
\section{Ball arithmetic}\label{app:cert}

The programs \texttt{mckean\_threshold.py} and \texttt{orders.py} use the library Arb \cite{Arb}. Every number is an interval with a rigorous radius, and an inequality is accepted only if it holds for the whole interval.

\subsection*{Quadrature}
If $F$ is analytic and $2\pi$-periodic with $|F|\le L$ on $|\Imag\vartheta|\le\alpha$, the trapezoidal rule with $n$ nodes satisfies \cite[Thm.~3.2]{TW}
\begin{equation}\label{trap}
 \Bigl|\frac1{2\pi}\int_0^{2\pi}F-\frac1n\sum_{j<n}F\bigl(\tfrac{2\pi j}n\bigr)\Bigr|\le\frac{2L}{\ee^{\alpha n}-1}.
\end{equation}
With $u=R\sin\vartheta$ and $v=R\cos\vartheta$,
\[
 \frac1\pi\int_{-R}^R\sin\sqrt{R^2-u^2}\,F(u)\dd u=\frac1{2\pi}\int_0^{2\pi}v\sin v\,F(u)\dd\vartheta,\qquad
 \frac{\mathrm d}{\mathrm dR}(\text{same})=\frac1{2\pi}\int_0^{2\pi}R\cos v\,F(u)\dd\vartheta .
\]
For $F(u)=\cosh u\sinh^2u/(1+P\sinh^2u)$ take $R\sinh\alpha=\frac\pi4$. In the strip $|\Imag u|,|\Imag v|\le\frac\pi4$, hence $|\sin v|,|\cos v|\le\cosh\frac\pi4$. Moreover $\Real\sinh^2u\ge-\frac12$, so $|1+P\sinh^2u|\ge\frac12$ and $|\sinh^2u/(1+P\sinh^2u)|\le\min(2\cosh^2(R\cosh\alpha),3/P)$. These bounds give $L$ in \eqref{trap} for $K$, $\partial_RK$, $\partial_PK$ and $\partial_R^2K$. For $D$ itself the function $F(u)=\cosh u/(1+P\sinh^2u)$ is used, which is at most $2\cosh(R\cosh\alpha)$ in the strip. The functions $(\ee^{-x}-1+x)/x^2$, $(1-\ee^{-x})/x$ and their derivatives are monotone and are evaluated at the ends of intervals.

\subsection*{Proposition~\ref{prop:lamstar}}
For $R\le\frac12$ we have $\sin\sqrt{R^2-u^2}\ge0$ in \eqref{K}. We use $\frac1{1+z}\ge\sum_{i<10}(-z)^i$ for $z\ge0$, expand $\cosh u\sinh^{2j}u$ in $\cosh((2i+1)u)$ and apply \eqref{coshL}. The result is
\[
 \frac K{s^3}\ge\sum_{i\ge0}s^i\kappa_i(P),\qquad \kappa_0=\tfrac{1-P}3,\quad \kappa_1=\tfrac19-\tfrac{2P}3+\tfrac{7P^2}{12},\ \dots
\]
with rational polynomials $\kappa_i$. With $W(s)=\sum_{i\ge1}s^{i-1}\kappa_i(1)$ and $B(s)=\sup_P\partial_P\sum_{i\ge1}s^{i-1}\kappa_i(P)$ the right side is at least $(1-P)(\frac13-sB)+sW$. On $0\le s\le\frac18$ the program finds $\frac13-sB\ge0.276$ and $W\ge0.024$.

For $R\ge\frac12$ a rectangle with centre $(R_0,\lambda_0)$ is accepted if the mean value form $F(R_0,\lambda_0)+\partial_RF\cdot(R-R_0)+\partial_\lambda F\cdot(\lambda-\lambda_0)$ is positive, with derivatives enclosed on the rectangle, for $F=K$ or $F=D$. Otherwise it is divided into four. Table~\ref{tab:cert} lists the parts.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}llr@{}}
\toprule
Region & Certified statement & Cells\\
\midrule
$0<R\le\frac12$, $0<P\le1$ & $K>0$ & series\\
$\frac12\le R\le12$, $0\le\lambda\le4.80$ & $K>0$ & $14\,964$\\
$R\in[\frac12,8.8]\cup[9.45,12]$, $4.80\le\lambda\le4.81$ & $K>0$ & $227$\\
$8.8\le R\le9.45$, $4.80\le\lambda\le4.81$ & $\partial_R^2K>0$ and $\partial_PK>0$ & $25\,672$\\
$4.81\le\lambda\le8$ & $K<0$ for some $R$ & $331$\\
\bottomrule
\end{tabular}
\caption{The parts of the certificate for Proposition~\ref{prop:lamstar}.}
\label{tab:cert}
\end{table}

\subsection*{Theorems~\ref{thm:orders} and~\ref{thm:ten}}
After the substitution $u=\sqrt wZ$ in the definition of $H$, and in \eqref{three-sym}, the integrands are $\ee^{-tu^2/2}$ times a bounded analytic function in a strip around the real axis. The trapezoidal rule on the line has an error bound of the same form as \eqref{trap} \cite[Thm.~5.1]{TW}. It holds for complex $t$ with $|t/t_0-1|\le\varrho$, and Cauchy's estimate transfers it to the Taylor coefficients at $t_0$ with a factor $\varrho^{-k}$. The values at $n=3$ and for $a_9$ were confirmed from the definition of $J$ by high-precision quadrature and finite differences.

\end{document}

%% file: fig_maps.tex
\begin{tikzpicture}
\node[anchor=south west,inner sep=0] (im) at (0,0) {\includegraphics[width=6.500in]{figures/maps.pdf}};
\begin{scope}[x={(im.south east)},y={(im.north west)},every node/.style={font=\small,inner sep=1pt}]
\node[anchor=north,font=\footnotesize] at (0.07876,0.46221) {$0$};
\node[anchor=north,font=\footnotesize] at (0.23072,0.46221) {$100$};
\node[anchor=north,font=\footnotesize] at (0.38267,0.46221) {$200$};
\node[anchor=east,font=\footnotesize] at (0.06954,0.51419) {$\frac14$};
\node[anchor=east,font=\footnotesize] at (0.06954,0.62961) {$\frac12$};
\node[anchor=east,font=\footnotesize] at (0.06954,0.74503) {$1$};
\node[anchor=east,font=\footnotesize] at (0.06954,0.86045) {$2$};
\node[anchor=south,rotate=90] at (0.03646,0.70250) {time $t$};
\node[anchor=south] at (0.29150,0.94365) {two atoms, weights $\frac12,\frac12$};
\node[anchor=north,font=\footnotesize] at (0.07876,0.08721) {$0$};
\node[anchor=north,font=\footnotesize] at (0.23072,0.08721) {$100$};
\node[anchor=north,font=\footnotesize] at (0.38267,0.08721) {$200$};
\node[anchor=east,font=\footnotesize] at (0.06954,0.11433) {$-2$};
\node[anchor=east,font=\footnotesize] at (0.06954,0.18600) {$0$};
\node[anchor=east,font=\footnotesize] at (0.06954,0.25767) {$2$};
\node[anchor=north] at (0.29150,0.04884) {order $k$};
\node[anchor=south,rotate=90] at (0.03646,0.20750) {$a_k(\frac12)$};
\node[anchor=south east,font=\footnotesize] at (0.49860,0.11505) {wrong sign};
\node[anchor=north,font=\footnotesize] at (0.56576,0.46221) {$0$};
\node[anchor=north,font=\footnotesize] at (0.71772,0.46221) {$100$};
\node[anchor=north,font=\footnotesize] at (0.86967,0.46221) {$200$};
\node[anchor=east,font=\footnotesize] at (0.55654,0.51419) {$\frac14$};
\node[anchor=east,font=\footnotesize] at (0.55654,0.62961) {$\frac12$};
\node[anchor=east,font=\footnotesize] at (0.55654,0.74503) {$1$};
\node[anchor=east,font=\footnotesize] at (0.55654,0.86045) {$2$};
\node[anchor=south] at (0.77850,0.94365) {three atoms, weights $\frac13,\frac13,\frac13$};
\node[anchor=north,font=\footnotesize] at (0.56576,0.08721) {$0$};
\node[anchor=north,font=\footnotesize] at (0.71772,0.08721) {$100$};
\node[anchor=north,font=\footnotesize] at (0.86967,0.08721) {$200$};
\node[anchor=east,font=\footnotesize] at (0.55654,0.11433) {$-2$};
\node[anchor=east,font=\footnotesize] at (0.55654,0.18600) {$0$};
\node[anchor=east,font=\footnotesize] at (0.55654,0.25767) {$2$};
\node[anchor=north] at (0.77850,0.04884) {order $k$};
\node[anchor=south east,font=\footnotesize] at (0.98559,0.11505) {wrong sign};
\node[anchor=north,font=\footnotesize] at (0.37500,0.37021) {$\le-3$};
\node[anchor=north,font=\footnotesize] at (0.53500,0.37021) {$0$};
\node[anchor=north,font=\footnotesize] at (0.58833,0.37021) {$1$};
\node[anchor=north,font=\footnotesize] at (0.69500,0.37021) {$\ge3$};
\node[anchor=east] at (0.36860,0.39150) {$a_k(t)$};
\end{scope}
\end{tikzpicture}

%% file: fig_defect.tex
\begin{tikzpicture}
\node[anchor=south west,inner sep=0] (im) at (0,0) {\includegraphics[width=5.900in]{figures/defect.pdf}};
\begin{scope}[x={(im.south east)},y={(im.north west)},every node/.style={font=\small,inner sep=1pt}]
\draw[line width=1.5pt,line cap=round,color={rgb,255:red,37;green,125;blue,224}] (0.11200,0.91865) -- (0.14590,0.91865);
\node[anchor=west] at (0.15607,0.91865) {$p=10^{-3}$};
\draw[line width=1.5pt,line cap=round,color={rgb,255:red,25;green,25;blue,25}] (0.11200,0.83413) -- (0.14590,0.83413);
\node[anchor=west] at (0.15607,0.83413) {$p=p_*$};
\draw[line width=1.5pt,line cap=round,color={rgb,255:red,244;green,114;blue,48}] (0.11200,0.74960) -- (0.14590,0.74960);
\node[anchor=west] at (0.15607,0.74960) {$p=10^{-5}$};
\node[anchor=north east] at (0.48100,0.31594) {$R_*=9.105$};
\node[anchor=north,font=\footnotesize] at (0.08500,0.15000) {$0$};
\node[anchor=north,font=\footnotesize] at (0.31000,0.15000) {$5$};
\node[anchor=north,font=\footnotesize] at (0.53500,0.15000) {$10$};
\node[anchor=north,font=\footnotesize] at (0.76000,0.15000) {$15$};
\node[anchor=north,font=\footnotesize] at (0.98500,0.15000) {$20$};
\node[anchor=east,font=\footnotesize] at (0.07568,0.33947) {$0$};
\node[anchor=east,font=\footnotesize] at (0.07568,0.57485) {$1$};
\node[anchor=east,font=\footnotesize] at (0.07568,0.81023) {$2$};
\node[anchor=north] at (0.53500,0.08455) {$R=\sqrt{2s}$};
\node[anchor=south,rotate=90] at (0.03754,0.57250) {$D(s)/\sqrt P$};
\end{scope}
\end{tikzpicture}

%% file: fig_contour.tex
\begin{tikzpicture}
\node[anchor=south west,inner sep=0] (im) at (0,0) {\includegraphics[width=6.300in]{figures/contour.pdf}};
\begin{scope}[x={(im.south east)},y={(im.north west)},every node/.style={font=\small,inner sep=1pt}]
\node[anchor=south,font=\footnotesize] at (0.55422,0.61868) {$V=3.2$};
\node[anchor=north,font=\footnotesize] at (0.34818,0.51566) {$V=4.4$};
\node[anchor=north,font=\footnotesize] at (0.49783,0.48132) {$V=8.08$};
\node[anchor=south] at (0.21804,0.58205) {$x_1$};
\node[anchor=south] at (0.43493,0.58205) {$x_2$};
\node[anchor=south] at (0.78196,0.58205) {$x_3$};
\node[anchor=north] at (0.32649,0.10813) {$m_1$};
\draw[black!55,line width=.4pt] (0.32649,0.11500) -- (0.32649,0.14500);
\node[anchor=north] at (0.60844,0.10813) {$m_2$};
\draw[black!55,line width=.4pt] (0.60844,0.11500) -- (0.60844,0.14500);
\node[anchor=west,font=\footnotesize] at (0.02718,0.91632) {atom 1 dominates};
\node[anchor=center,font=\footnotesize] at (0.27877,0.18368) {atom 2 dominates};
\node[anchor=east,font=\footnotesize] at (0.97282,0.18368) {atom 3 dominates};
\node[anchor=south] at (0.17467,0.74689) {$\Gamma_w$};
\end{scope}
\end{tikzpicture}

%% file: fig_order.tex
\begin{tikzpicture}
\node[anchor=south west,inner sep=0] (im) at (0,0) {\includegraphics[width=5.900in]{figures/order.pdf}};
\begin{scope}[x={(im.south east)},y={(im.north west)},every node/.style={font=\small,inner sep=1pt}]
\node[anchor=north west,font=\footnotesize] at (0.10219,0.30886) {orders $n\le4$: the sign is correct for every law on the line \cite{CG}};
\node[anchor=south] at (0.65338,0.49738) {$n=10$};
\node[anchor=north,font=\footnotesize] at (0.10665,0.17660) {$10^{-9}$};
\node[anchor=north,font=\footnotesize] at (0.30184,0.17660) {$10^{-7}$};
\node[anchor=north,font=\footnotesize] at (0.49703,0.17660) {$10^{-5}$};
\node[anchor=north,font=\footnotesize] at (0.69222,0.17660) {$10^{-3}$};
\node[anchor=north,font=\footnotesize] at (0.88741,0.17660) {$10^{-1}$};
\node[anchor=east,font=\footnotesize] at (0.07568,0.20000) {$0$};
\node[anchor=east,font=\footnotesize] at (0.07568,0.46552) {$10$};
\node[anchor=east,font=\footnotesize] at (0.07568,0.73103) {$20$};
\node[anchor=north] at (0.53500,0.10000) {$\mathbb P(X=0)$};
\node[anchor=south,rotate=90] at (0.03924,0.58500) {first wrong order $n$};
\end{scope}
\end{tikzpicture}

%% file: fig_triangle.tex
\begin{tikzpicture}
\node[anchor=south west,inner sep=0] (im) at (0,0) {\includegraphics[width=5.900in]{figures/triangle.pdf}};
\begin{scope}[x={(im.south east)},y={(im.north west)},every node/.style={font=\small,inner sep=1pt}]
\node[anchor=north] at (0.45738,0.26405) {$f=-0.201$ at $R=16.45$};
\draw[line width=1.5pt,line cap=round,color={rgb,255:red,244;green,114;blue,48}] (0.50800,0.93467) -- (0.54190,0.93467);
\node[anchor=west] at (0.55207,0.93467) {weights $\tfrac13,\tfrac13,\tfrac13$};
\draw[line width=1.5pt,line cap=round,color={rgb,255:red,37;green,125;blue,224}] (0.75100,0.93467) -- (0.78490,0.93467);
\node[anchor=west] at (0.79507,0.93467) {weights $\tfrac6{10},\tfrac3{10},\tfrac1{10}$};
\node[anchor=north,font=\footnotesize] at (0.08500,0.16300) {$0$};
\node[anchor=north,font=\footnotesize] at (0.31000,0.16300) {$10$};
\node[anchor=north,font=\footnotesize] at (0.53500,0.16300) {$20$};
\node[anchor=north,font=\footnotesize] at (0.76000,0.16300) {$30$};
\node[anchor=north,font=\footnotesize] at (0.98500,0.16300) {$40$};
\node[anchor=east,font=\footnotesize] at (0.07568,0.30432) {$0$};
\node[anchor=east,font=\footnotesize] at (0.07568,0.55552) {$2$};
\node[anchor=east,font=\footnotesize] at (0.07568,0.80672) {$4$};
\node[anchor=north] at (0.53500,0.09100) {$R=\sqrt{2s}$};
\node[anchor=south,rotate=90] at (0.04263,0.57750) {$f(s)$};
\end{scope}
\end{tikzpicture}